\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\usepackage{accsupp}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{equivasymptotic}{224D}
  \pdfglyphtounicode{greatermuch}{226B}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{bracketrightBigg}{005D}
  \pdfglyphtounicode{floorleftbig}{230A}
  \pdfglyphtounicode{floorleftBig}{230A}
  \pdfglyphtounicode{floorleftbigg}{230A}
  \pdfglyphtounicode{floorleftBigg}{230A}
  \pdfglyphtounicode{floorrightbig}{230B}
  \pdfglyphtounicode{floorrightBig}{230B}
  \pdfglyphtounicode{floorrightbigg}{230B}
  \pdfglyphtounicode{floorrightBigg}{230B}
  \pdfglyphtounicode{ceilingleftbig}{2308}
  \pdfglyphtounicode{ceilingleftBig}{2308}
  \pdfglyphtounicode{ceilingleftbigg}{2308}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightbig}{2309}
  \pdfglyphtounicode{ceilingrightBig}{2309}
  \pdfglyphtounicode{ceilingrightbigg}{2309}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{radicalbig}{221A}
  \pdfglyphtounicode{radicalBig}{221A}
  \pdfglyphtounicode{radicalbigg}{221A}
  \pdfglyphtounicode{radicalBigg}{221A}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{braceleftBig}{007B}
  \pdfglyphtounicode{braceleftbigg}{007B}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{bracerightbigg}{007D}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
\fi
\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\cor}{\operatorname{cor}}
\newcommand{\Ent}{\mathsf H}

\newcommand{\poly}{\operatorname{poly}}
\newcommand{\bp}{\mathcal B}

\newcommand{\dd}{\mathrm d}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\setlist{itemsep=2pt,topsep=4pt}
\title{Time-Space Lower Bounds for Boolean Branching Programs\\with Unrestricted Rereading}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{pdftitle={Time-Space Lower Bounds for Boolean Branching Programs with Unrestricted Rereading},pdfauthor={Akihiro Koide}}
\begin{document}
\maketitle
\begin{abstract}
How much does a small memory cost when a computation can return to any input bit?
We construct two families of Boolean cubics on $N$ input bits.
One has coefficients computable in logarithmic space and $N=2n$.
The other has nonuniform linear-size fan-in-two circuits and $N=131n$.
For either family put $P=n/(S+1)$ and let $P$ tend to infinity.
A randomized branching program of width $2^S$ needs
$\Omega(n\log P/\log\log P)$ probes to obtain constant advantage on uniform inputs.
A sound nondeterministic program with $2^S$ states needs
$\Omega(n\sqrt{\log P}/\log\log P)$ probes even if short accepting walks are required only on a constant fraction of one level set.
For the second family every linear-size circuit contains a linear-size expanding subgraph whose gate values retain entropy after prediction from a common set of inputs and a bounded number of additional bits per gate.
The randomized bound combines a sample of input addresses with high moments controlled by binary Gram matrices.
The nondeterministic bound controls the loss of conditional variance when ordered certificates are revealed.
We also give a quartic example with a public random parameter, an extension to partially coherent queries and an obstruction to predicting probe counts.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

Consider a computation that has room for $S$ bits and must return one bit.
After reading a bit it may choose any address, including the same one again.
In linear time it could inspect every position twice, or return to a few positions thousands of times.
A lower bound based on finding variables that are read only once can therefore lose all its force very early.
We study the total number of probes, including repetitions, with no bound on the number of visits to any individual address.

The functions in the main theorem have a simple form. With addition and multiplication over $\F$, they are
\begin{equation}\label{eq:fun}
 \copyeq{f(x,y) = sum_(j=1)^m Q_j(x) y_j (mod 2)}
 {f(x,y)=\sum_{j=1}^m Q_j(x)y_j},
 \qquad x\in\F^n,\quad y\in\F^m ,
\end{equation}
where $Q$ is quadratic and $m=\Theta(n)$. The same map will resist two quite different uses of the memory.
A randomized computation has to correlate with the sign $\chi_f=(-1)^f$.
A nondeterministic one only has to certify a value, and may use a different witness for each input.
For the second task even the \emph{existence} of short witnesses on a small part of the correct level set will be costly.

\subsection{Bounds and models}

Write $N=n+m$, $[n]=\{1,\dots,n\}$, and $\log=\log_2$. We use $\ln$ for the natural logarithm.
In each family $N/n$ is a fixed constant. We state time bounds in terms of the row length $n$ and count probes to \emph{both} blocks.
We write $H_2(t)=-t\log t-(1-t)\log(1-t)$, with $0\log 0=0$.

A deterministic program is layered, with at most $2^S$ states per layer.
A step may query a bit and choose the next state according to its value, or make an input-independent move.
The final state specifies the output. We allow a distribution over such programs, sampled independently of the input.
Time $T$ is the worst-case number of probes. Width is measured at the probe layers, indexed by probe number.
We compress input-independent moves between probes into a transition and pad a halted path by idle steps.
Thus the address of the next probe, or the decision to idle, is determined by the state and the layer.
With the layer number free, this model includes programs with at most $2^S$ vertices and at most $T$ tests on any input, by unfolding time and retaining terminal states.
We put
\[
 \cor(f,\bp)=\E_{x,y,\xi}(-1)^{f(x,y)+\bp_\xi(x,y)}
\]
under independent fair bits and the program randomness $\xi$.
The success probability is $(1+\cor(f,\bp))/2$.

A nondeterministic program is a directed graph with $s$ states, a source and a target.
An edge is free or labelled by an input literal. A walk is enabled if all its literals are true, and its length counts only tested literals.
Cycles and arbitrary fan-out are allowed. For $a\in\{0,1\}$ the program is \emph{sound for $a$} if any input enabling a source-to-target walk satisfies $f=a$.
Let $A_T$ be the inputs enabling at least one such walk of length at most $T$.
There is no condition on other walks on those inputs or on the lengths of inconsistent walks.
One can also impose soundness only up to length $T$ by taking interval budgets that sum to $T$, as in Section~\ref{sec:nbp}.

\begin{theorem}[Two cubic families]\label{th:main}
There are two families of functions of the form \eqref{eq:fun}, of algebraic degree three for all sufficiently large $n$.
For the first, $\copyeq{m = n}{m=n}$ and the coefficients are computable in deterministic logarithmic space.
For the second, $\copyeq{m = 130 n}{m=130n}$ and there are nonuniform circuits of $O(n)$ two-input gates.
Each family is fixed independently of all program parameters.
Both satisfy the following bounds.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item\label{it:random}
Let $\copyeq{P = n / (S+1) tends to infinity}{P=n/(S+1)\to\infty}$. For any fixed $\copyeq{0 < eps <= 1}{0<\eps\le1}$ and any randomized program,
\begin{equation}\label{eq:random}
 \copyeq{T <= eps n log P / (128 log log P) implies abs(cor(f,B)) <= exp(-c n P^(-eps / 2))}
 {T\le \frac{\eps n\log P}{128\log\log P}
 \quad\Longrightarrow\quad
 |\cor(f,\bp)|\le \exp(-c nP^{-\eps/2})}
\end{equation}
for all sufficiently large $P$, with an absolute $\copyeq{c > 0}{c>0}$.
\item\label{it:nondet}
For either $a$ and a sound program with $\copyeq{A_T is nonempty}{A_T\ne\varnothing}$, put
\begin{equation}\label{eq:defD}
 \copyeq{beta = N - log |A_T|, D = n / (1 + beta + log s + log(n+1))}
 {\beta=N-\log|A_T|,\qquad D=\frac{n}{1+\beta+\log s+\log(n+1)}}.
\end{equation}
As $\copyeq{D tends to infinity}{D\to\infty}$,
\begin{equation}\label{eq:nondet}
 \copyeq{T >= c n sqrt(ln D) / ln ln D}
 {T\ge c n\,\frac{\sqrt{\ln D}}{\ln\ln D}} .
\end{equation}
\end{enumerate}
\end{theorem}

For either function $|\E\chi_f|\le 2^{-\Omega(n)}$ by the row separation in Section~\ref{sec:maps}.
Hence $\beta=O(1)$ if short witnesses exist on any fixed positive fraction of one level set.
When $S=\log s$ and $\beta=O(1)$, $\log D$ has the same order as $\log P$. For $S<\log(n+1)$ both are asymptotic to $\log n$, and otherwise $D=\Theta(P)$.
More generally, for polynomially many states and even for $\Pr[A_T]\ge n^{-C}$ with fixed $C$, the nondeterministic lower bound is $\Omega(n\sqrt{\log n}/\log\log n)$.
At polynomial width the randomized lower bound for fixed advantage is $\Omega(n\log n/\log\log n)$.

\begin{corollary}[Linear time]\label{cor:linear}
For each fixed $K$, programs using at most $Kn$ probes need $2^{\Omega_K(n)}$ states to achieve any fixed positive randomized advantage or to decide either level set nondeterministically.
More precisely, for nondeterministic programs $\beta+\log s=\Omega_K(n)$ whenever $A_T$ is nonempty.
These conclusions hold even for a function computable with a linear number of two-input gates.
\end{corollary}
\begin{proof}
Fix $K$. With $\eps=1/2$, choose $P_0(K)$ so that for every $P\ge P_0(K)$ the time allowance in \eqref{eq:random} is at least $Kn$ and the estimate applies.
Since $P\le n$, the correlation is then at most $\exp(-c n^{3/4})$, below any fixed positive advantage for sufficiently large $n$.
Thus $S+1>n/P_0(K)$ once $n$ is large. The threshold in $n$ may depend on the advantage.
Likewise the right side of \eqref{eq:nondet} exceeds $Kn$ whenever $D$ exceeds a constant depending only on $K$.
Solving for $\beta+\log s$ and using $\log(n+1)=o(n)$ proves the claim.
\end{proof}

A linear-size circuit with shared wires can retain all intermediate values.
The separation concerns the cost of computing the same function by a program with little working memory.
It gives no superlinear lower bound on gate count.
In particular, the graph problems and gate lower bounds for edge masks in Koide~\cite[Theorem~1.1]{Koide} concern different functions and a different resource. We use no circuit lower bound here.

\subsection{Background and scope}\label{sec:prior}

Beame, Jayram and Saks~\cite{BJS} obtained an exponential lower bound for general Boolean branching programs at time $(1+\epsilon)N$ for some $\epsilon>0$.
Their decomposition into pseudo-rectangles~\cite[Theorem~1]{BJS} also treats nondeterminism.
Ajtai~\cite{Ajtai} proved an exponential size lower bound for deterministic Boolean branching programs at every fixed linear time.
Beame, Saks, Sun and Vee~\cite{BSSV} obtained randomized bounds by separating intervals of a computation and extracting rectangles.
For binary input, writing $2^S$ for their size bound, their Theorem~6.6 gives order
$n\sqrt{\log(n/S)/\log\log(n/S)}$ under an error bound of order $n/T$.
Corollary~6.7 gives order $n\sqrt{\log(n/S)}/(\log\log(n/S))^{3/2}$ at constant error.
Theorem~6.9 allows a field of size at least $n$ and charges one probe per symbol.
Theorem~\ref{th:main}\ref{it:random} improves the orders of the first two binary bounds for the task of exhibiting a hard decision problem.
It uses different functions, allows width $2^S$ separately at each layer and bounds absolute correlation on uniform inputs. A worst-case error guarantee below $1/2$ by a fixed constant implies the required average advantage.
The distinction between one output and several matters here. A program may compute a single parity of many values without ever storing the values separately.

For nondeterministic programs two parameters have played distinct roles.
One is the input alphabet. Jukna~\cite[Theorem~1]{Jukna} obtains exponential size in the number of data symbols for a time budget of $kn$ data tests with alphabet size a prime power at least $2^{3k+10}$.
Cook, Edmonds, Medabalimi and Pitassi~\cite[Theorem~1 and Corollary~2]{CEMP} give a ternary semantic read-once bound.
The other parameter is the set of addresses visited repeatedly.
Jukna~\cite[Problems 16.12 and 17.5]{Book} asks for exponential size bounds under two restrictions on \emph{all} consistent source-to-target paths. The first forbids repeated tests. The second bounds the length by the number of input bits.
Pothula~\cite{Pothula} gives a one-witness result allowing a small linear number of distinct repeated addresses.
Xiao and Huang~\cite[Theorem~3 and Corollary~17]{XH} bound the fraction of positive inputs having witnesses with few repeated data addresses.
Xiao~\cite{Xiao} studies hierarchies for the support of rereading in uniform nondeterministic logspace.
Li~\cite[Theorem~1]{Li} allows a linear number of leaf queries on every source-to-sink path in tree evaluation.

These promises differ even for two scans of the input. Two scans repeat every position and have total length $2N$.
Visiting just one address an arbitrary number of times has small repeat support and unbounded length.
For every fixed $K$, Corollary~\ref{cor:linear} covers length up to $KN$ by rescaling $K$ by $N/n$. In particular it implies both size bounds in~\cite{Book}, since a consistent accepting path satisfying either restriction has length at most $N$.
Here only one short walk per input counted in $A_T$ is required, with no bound on repeat support.
The small-support results permit arbitrarily long witnesses and so cover a different regime.
We draw on the idea of recording local witnesses in~\cite{Pothula} and on the triangular argument for private certificates in~\cite[Lemma~8]{XH}.
We will need a bound on the \emph{sum of posterior biases} for arbitrary correlated input laws, including after partial revelation.

\subsection{How the two proofs fit together}

A small coordinate subcube in the $x$ block supplies rows of the sign matrix of $f$.
The average of a product of $2r$ rows over the column block is zero unless the row parameters have zero binary Gram matrix.
We require more. For each common exterior, every product with nonzero binary Gram matrix must remain orthogonal to \emph{all} functions of low Fourier degree in the column block.
This extra distance permits the following two uses of the same rows.

\begin{enumerate}[leftmargin=*,label=\textnormal{\arabic*.}]
\item For randomized programs, a short collection of intervals accounts for all visits to many row addresses.
We locate such intervals by sampling a few addresses. Once their sample records and the boundary states are fixed, their contribution has low column degree.
The remaining intervals can omit different sets on different paths. Reweighting by the number of omitted subsets converts this sum into a high moment, without guessing the whole omitted set.
\item For nondeterministic programs, fixing boundary states gives an intersection of disjunctions of short terms. The first true term in an interval can reveal facts about coordinates absent from that term.
We measure this extra information by the drop of a conditional variance.
A family of noisy observations of the row bits controls the drop until almost all intervals have been exposed.
The last step produces a monochromatic rectangle on coordinates chosen from the input itself. The same Gram count excludes enough such rectangles to give the bound.
\end{enumerate}

Section~\ref{sec:maps} constructs both maps. Sections~\ref{sec:selection} and~\ref{sec:moments} prove the randomized bound.
Sections~\ref{sec:nbp}--\ref{sec:rectangle} prove the nondeterministic bound.
Section~\ref{sec:applications} gives consequences for local ambiguity and for fixed clause patterns.
Sections~\ref{sec:difference}--\ref{sec:quantum} develop a second proof method based only on first differences.
It yields a four-factor formula, a second linear-size construction and bounds with quantum access to one block.
Section~\ref{sec:counts} shows how the cost increases when read counts can be predicted.
Section~\ref{sec:sep} returns to the linear-size circuit and bounds the information retained at a separator.

\section{Quadratic maps with separated row products}\label{sec:maps}

For $U\subseteq[n]$, write $(p,a)$ for the vector equal to $p$ on $U$ and $a$ off $U$.
All ranks in this paper are binary unless stated otherwise.
A quadratic map has coordinates of degree at most two in the multilinear representation over $\F$.
For Fourier degree we use the real or complex expansion in signs $(-1)^{x_i}$.

\begin{definition}\label{def:maps}
A sequence of quadratic maps $Q\colon\F^n\to\F^m$ has the \emph{separation property} with constants $\ell_0$ and $\delta>0$ if the following holds for all sufficiently large $n$.
For each integer $\ell_0\le\ell\le\ceil{\log n}$, let
$r=8\ell$ and $1\le u=|U|\le n2^{-\ell}$.
For each $u\times 2r$ matrix $P_0=[p_1,\ldots,p_{2r}]$ and each common exterior $a$, put
\[
 M=P_0P_0^{\mathsf T},\qquad
 w=\sum_{i=1}^{2r}Q(p_i,a).
\]
We require
\begin{equation}\label{eq:sep}
 \copyeq{M = 0 implies w = 0, M nonzero implies wt(w) >= delta m}
 {M=0\ \Longrightarrow\ w=0,\qquad M\ne0\ \Longrightarrow\ \wt(w)\ge\delta m}.
\end{equation}
\end{definition}
The first implication is automatic. Constant terms occur an even number of times, the diagonal of $M$ is $\sum_i p_i$, and the off-diagonal entries give the mixed terms.
The second implication says that the row product indexed by $P_0$ is a character in $y$ of weight at least $\delta m$ whenever $M\ne0$.

\begin{lemma}[Count of vanishing products]\label{lem:gram}
For $2r$ independent uniform points of $\F^u$,
\begin{equation}\label{eq:gram}
 \copyeq{Pr(P_0 P_0^T = 0) <= 2^(2r + r^2 - r u)}
 {\Pr[P_0P_0^{\mathsf T}=0]\le 2^{2r+r^2-ru}} .
\end{equation}
If the points are uniform in a nonempty subset of size $a_0$, the bound becomes $2^{2r+r^2}a_0^{-r}$.
\end{lemma}
\begin{proof}
The row space is contained in its orthogonal complement for the nondegenerate dot product in dimension $2r$, so the column rank is at most $r$.
Choose $r$ positions spanning the columns, specify those points, and represent each remaining column by $r$ coefficients. This gives at most $2^{2r}a_0^r2^{r^2}$ lists.
\end{proof}

For four points the exact count on any set of size $a_0$ is $3a_0^2-2a_0$.
Indeed the diagonal condition forces the fourth point to be the sum of the first three.
Translating all four points by the first leaves the Gram sum unchanged and gives the list $0,b,c,b+c$ with Gram sum $bc^{\mathsf T}+cb^{\mathsf T}$.
It vanishes precisely when $b,c$ are dependent, or equivalently the original points occur in pairs.
The three pairings overlap only on the $a_0$ constant lists.

Two easy consequences will be useful. On a fixed subcube at scale $\ell_0$, distinct $p,p'$ give distinct $Q(p,a),Q(p',a)$ by using the two points and padding with identical pairs.
Thus $|\E\chi_f|=\Pr[Q(x)=0]\le 2^{-\floor{n2^{-\ell_0}}}$.
Moreover, a parallelogram $0,e_i,e_j,e_i+e_j$ in the free coordinates with $i\ne j$ has a nonzero Gram sum. Some coordinate has a nonzero mixed term, so $f$ has degree exactly three.

\subsection{An explicit family}\label{sec:explicit}

We give a construction for which the coefficient of any specified monomial is computable in space $O(\log n)$ given $1^n$ and the indices.
This also puts evaluation in deterministic logarithmic space.
We will use binary fields of degrees $d=2\cdot3^j$, with polynomial basis modulo
\[
 X^d+X^{d/2}+1.
\]
This is the cyclotomic polynomial of order $3^{j+1}$. The order of $2$ modulo $3^{j+1}$ is $2\cdot3^j$.
Indeed $4-1$ has 3-adic valuation one, and cubing a number congruent to $1$ modulo $3$ adds exactly one to the valuation of its difference from $1$.
The Frobenius orbit of a primitive root therefore has length $d$, proving irreducibility.

\begin{lemma}[Short linear tests]\label{lem:sparse}
For $q=\floor{n2^{-\ell}}\ge1$, $\ell\ge8$, a binary linear map $A_\ell$ with
$O(n(\ell+1)2^{-\ell/8})$ output bits can be constructed whose kernel contains no nonzero word of weight at most $q$.
\end{lemma}
\begin{proof}
Let $d$ be the least allowed degree at least $\ceil{\log n}$, so $d\le3\ceil{\log n}$.
Make consecutive blocks of $d$ bits, padding the last with zeros. Put $t=\floor{d2^{-\ell/8}}$.
If $t>0$, use in every block the same projection of a field multiple to its first
\[
 \copyeq{b = ceil(log(1 + sum_(i=1)^t binom(d,i)))}{b=\ceil{\log\bigg(1+\sum_{i=1}^t\binom di\bigg)}}
\]
bits. The multiplier can detect every nonzero word of weight at most $t$.
For each such word a uniform multiplier fails with probability $2^{-b}$, and the union bound is strictly below one. Choose the first multiplier that works.
For $t=0$ put $b=0$. The bound
$\copyeq{sum_(i=0)^t binom(d,i) <= 2^(d H_2(t/d))}{\sum_{i\le t}\binom di\le2^{dH_2(t/d)}}$ gives $b=O(d(\ell+1)2^{-\ell/8})$, including rounding when $t>0$.

An undetected word of weight at most $q$ has at most $w_0=\floor{q/(t+1)}$ nonzero blocks.
Give the blocks distinct labels $\alpha_i$ in the field.
For block values $z_i$, append the coordinates of
$\sum_i\alpha_i^j z_i$ for $0\le j<w_0$, with $0^0=1$.
The first as many equations as there are nonzero blocks form an invertible Vandermonde system on those blocks.
The additional length is at most $qd/(t+1)\le q2^{\ell/8}$. This proves the claim.
\end{proof}

Embed the output of $A_\ell$ by zero padding in the least allowed field of adequate degree, and call the resulting linear form $z_\ell$.
At scale $\ell$ concatenate the binary coordinates of
\begin{equation}\label{eq:moore}
 \copyeq{z_l, z_l^(1+2^j) for 1 <= j <= 16 l}
 {z_\ell,\qquad z_\ell^{1+2^j}\quad(1\le j\le16\ell)} .
\end{equation}
Each is quadratic because Frobenius powers are linear.
Take scales in decreasing order starting at $\floor{\log n}$, stopping before the combined length exceeds $\floor{n/16}$ or the scale falls below $8$.
The sum of the bounds $O(n(\ell+1)^2 2^{-\ell/8})$ shows that all scales above a fixed $\ell_0$ are included. Call the combined word $Z(x)$.

\begin{lemma}\label{lem:dual}
If $\sum_i Z(p_i,a)=0$ under Definition~\ref{def:maps}, then $M=0$.
\end{lemma}
\begin{proof}
Write $z_\ell(p,a)=c^{\mathsf T}p+b_0$. The entries of $c$ are independent over $\F$ by Lemma~\ref{lem:sparse}. The linear component forces $\sum_i p_i=0$.
Consequently all terms containing $b_0$ disappear from the other sums, giving
\[
 c^{\mathsf T}M c^{[2^j]}=0\qquad (1\le j\le 2r),
\]
where the power is coordinatewise.
If $M$ has positive rank $d_0\le 2r$, write $M=L R^{\mathsf T}$ with both factors of full column rank $d_0$ over $\F$.
Both $L^{\mathsf T}c$ and $R^{\mathsf T}c$ have independent entries over $\F$.
The first $d_0$ Frobenius powers, starting at $j=1$, of the second vector span the field space of dimension $d_0$.
Otherwise a nonzero polynomial $\sum_{j=0}^{d_0-1}a_j X^{2^j}$ vanishes on all the squared entries and hence on their binary span, giving $2^{d_0}$ roots.
The equations force $L^{\mathsf T}c=0$, a contradiction.
\end{proof}

Encode $Z$ with a length-$n$ binary linear map. Use the small field of degree $d$ from Lemma~\ref{lem:sparse}.
Split $Z$ into consecutive blocks of $d$ bits (pad the last with zeros), use them as coefficients of a polynomial $P_1$, and put $b_1=\floor{n/(2d)}$.
Let $\alpha_i$ be the field element with coefficient vector given by the $d$ low-order bits of $i$, in increasing order of significance. Concatenate
\[
 (P_1(\alpha_i),\,\alpha_iP_1(\alpha_i))\qquad(0\le i<b_1)
\]
in the same binary basis and append $n-2db_1$ zero bits.
There are enough distinct evaluation points since $b_1\le n\le2^d$.
For $Z\ne0$ one has $\deg P_1<|Z|/d\le n/(16d)<b_1/4$ for large $n$.
Thus fewer than $b_1/4$ pairs vanish. In each other pair dividing the second entry by the first recovers $\alpha_i$, so all nonzero pairs are distinct.
Fewer than $2^{2dH_2(1/128)}=o(b_1)$ possible pairs have weight below $d/64$, since $6H_2(1/128)<1$.
At least $b_1/2$ pairs have weight at least $d/64$, giving weight at least $n/512$.
This supplies $Q$ with $m=n$ and proves \eqref{eq:sep}.

\paragraph{Space for generating coefficients.}
Block labels, multipliers, words and binomial counts for a small field use $O(\log n)$ bits.
All short tests can be enumerated with these counters. One can round $t$ by comparing eighth powers.
For a large field of degree $d'$, the reduction of a monomial first reduces the exponent modulo $3d'/2$.
An exponent $d'+i$ in the remaining upper range gives the two monomials of exponents $i$ and $i+d'/2$.
Consequently a coordinate of a product or of a Frobenius power in \eqref{eq:moore} can be generated by looping over input basis indices and keeping a parity bit.
This works even though an entire large field element need not fit in memory.
For each required output bit recompute the necessary input bits of the final encoder.
All loops have polynomial range and bounded nesting depth.
Evaluating a coordinate on the zero vector, unit vectors and sums of two unit vectors recovers its coefficients by binary differences.
For lengths with no eligible scale take $Z$ empty and $Q=0$.

\subsection{A family with a linear-size circuit}\label{sec:linear}

We give the short nonuniform encoding argument in full. Linear-time error-correcting codes with considerably more structure are known, for example from Spielman~\cite{Spielman}.
Here we need only distance and a linear number of two-input XOR gates.

\begin{lemma}\label{lem:code}
There is a systematic binary linear map $D_n\colon\F^n\to\F^{129n}$ computable with $O(n)$ XOR gates, of relative distance at least $\delta_0=1/(129\cdot256)$.
\end{lemma}
\begin{proof}
Start with repetition for $n=1$. For $n\ge2$ let $b=\ceil{n/2}$ and send each input position to eight independent uniform boxes among $b$, allowing repetitions.
Take the parity in each box to form $A x$.
The probability that some $s\le n/256$ positive number of positions reach at most $4s$ boxes is bounded by
\[
 \sum_{1\le s\le n/256}\binom ns\binom b{4s}(4s/b)^{8s}
 \le \sum_{1\le s\le n/256}\big[e^5 8^4(s/n)^3\big]^s<1.
\]
The last sum is bounded by a geometric series of ratio less than $1/20$.
Fix a choice avoiding the event. Every nonzero support of size at most $n/256$ sends exactly one copy to some box.

To a codeword of $D_b$ apply a map $C$ with $128n$ independent random rows.
For each row sample $\ceil{1/\delta_0}$ positions with replacement and include each sampled bit independently with probability $1/2$ in the parity.
On any fixed nonzero codeword the chance of a one is at least $(1-e^{-1})/2>1/4$.
The probability of fewer than $16n$ ones is at most $e^{-4n}$ by the multiplicative Chernoff bound.
A union bound over $2^b$ words fixes $C$.
Now set $D_n x=(x,C D_b(Ax))$. The first part handles weight at least $n/256$ and the last handles all smaller positive weights.
The size recurrence has one recursive call and linear overhead.
\end{proof}

Write $D=D_n$ in this subsection. For any nonzero binary matrix $M$ of size $n\times n$, the fraction of ones in $D M D^{\mathsf T}$ is at least $\delta_0^2$.
Indeed a nonzero column of $M$ gives at least $\delta_0(129n)$ nonzero rows of $DM$, each encoded to relative weight at least $\delta_0$.

Choose $n$ independent ordered pairs $(a_i,b_i)$ of uniform positions in $[129n]$ and put
\begin{equation}\label{eq:linear}
 \copyeq{Q(x) = (D x, ((D x)_(a_i) (D x)_(b_i))_(i=1)^n)}
 {Q(x)=\big(Dx,\,((Dx)_{a_i}(Dx)_{b_i})_{i=1}^n\big)}.
\end{equation}
For one nonzero $M$, the chance that fewer than $\delta_0^2n/2$ pairs hit ones in $DMD^{\mathsf T}$ is at most $\exp(-\delta_0^2 n/8)$.
For a fixed $\ell$ let $q=\floor{n2^{-\ell}}$. If $q\ge1$, the number of matrices supported on some $U\times U$ with $|U|\le q$ and of rank at most $16\ell$ is bounded by
\[
 \binom nq 2^{32\ell q}\le 2^{O(n(\ell+1)2^{-\ell})}.
\]
Enlarge $U$ to size $q$ and factor the matrix on $U$.
Taking $\ell_0$ sufficiently large, the sum of failure probabilities over all these matrices and scales is less than one.
Fix the pairs once for each $n$.

If $\sum_i p_i\ne0$, the first block of \eqref{eq:linear} gives the required weight.
Otherwise the common exterior cancels in the quadratic sums and the last block samples $DMD^{\mathsf T}$ with $M$ extended by zeros.
Thus \eqref{eq:sep} holds with $\delta=\delta_0^2/260$.
Sharing the computation of $Dx$ gives an $O(n)$-gate circuit for \eqref{eq:fun}, including the final inner product.
All gates have fan-in two and XOR can also be implemented at constant cost over the usual Boolean basis.

\section{Choosing intervals without revealing the path}\label{sec:selection}

We separate the choice of intervals from the algebra of the target function.
This makes explicit which part of the argument uses a probability distribution on computations.
Let $A\to\infty$ be a real scale with $A\le n$ and $S\le n/A$. Throughout this section put
\begin{equation}\label{eq:scale}
 \begin{gathered}
 \copyeq{L = log A, k = L / (128 log L), B = ceil(A^(1/8))}{L=\log A,\qquad k=\frac{L}{128\log L},\qquad B=\ceil{A^{1/8}}},\\
 \copyeq{a_0 = ceil(n A^(-7/16)), v = floor(n A^(-gamma)), gamma = 1/32 or 1/16.}{a_0=\ceil{n A^{-7/16}},\qquad v=\floor{n A^{-\gamma}},
 \qquad \gamma\in\{1/32,1/16\}.}
 \end{gathered}
\end{equation}
Use $B$ intervals with respective probe budgets $w_j$ and
$\sum_j w_j\le kn$. For ordinary programs take consecutive intervals as equal in length as possible.
Let $b_0=n/(C_0 L)$ for a sufficiently large fixed $C_0$.
The sampling estimates hold with any fixed $C_0>0$.
When applying the separation property we take $C_0>16/\delta$.

\subsection{A short set of intervals}

An interval record $\tau_j$ has a fixed label $I_{j,\tau_j}\subseteq[n]$.
In a classical computation it is the set of $x$ addresses visited in that interval.
Given a complete record $\tau$ and $C\subseteq[B]$, let
\[
 V_C(\tau)=[n]\setminus\bigcup_{j\notin C} I_{j,\tau_j}.
\]
We call $C$ blue and the other intervals red. We seek a choice with few blue probes and many positions outside the red labels.
Here and below the labels can overlap arbitrarily.

\begin{lemma}\label{lem:choice}
If $w_j\le\ceil{kn/B}$ for all $j$ and $\sum_j |I_{j,\tau_j}|\le kn$, there is a $C$ with
$\sum_{j\in C}w_j\le b_0$ and $|V_C(\tau)|\ge 2v$.
This holds also for any $B'\ge A^{1/8}$ in place of $B$ if the nonnegative integer budgets still sum to at most $kn$ and each is at most $\ceil{kn/B'}$.
\end{lemma}
\begin{proof}
Select intervals independently with probability $p=1/(4C_0 kL)$.
Writing $d_i$ for the number of labels containing $i$, Jensen's inequality yields
\[
 \E |V_C|=\sum_i p^{d_i}\ge n p^k,\qquad p^k\ge A^{-1/50}
\]
for sufficiently large $A$, since $k\log(1/p)/L\to1/64$.
When $B'\le kn$, more than $b_0$ selected probes requires more than $2pB'$ selected intervals.
The latter has probability at most $\exp(-pB'/3)=o(p^k)$.
For $B'>kn$ the budgets are zero or one and the same tail estimate applies to the number of selected positive budgets with threshold $b_0$, giving probability at most $\exp(-b_0/4)$.
In either case $\E[|V_C|\ind_{\sum_{j\in C}w_j\le b_0}]\ge np^k/2>2v$.
\end{proof}

The choice from this lemma may depend on the whole computation.
Using it inside a product of interval probabilities could couple the two colors.
We next find a choice using only a short record for each interval.
Allow each interval also to have an integer label $0\le e_{j,\tau_j}\le n$.
A budget $e$ for the sum of red labels will be useful for quantum queries. Use $e_{j,\tau_j}=e=0$ in the classical case.
Let $\mathcal G$ be the event that some $C$ satisfies
\begin{equation}\label{eq:good}
 \sum_{j\in C}w_j\le b_0,\qquad |V_C|\ge 2v,\qquad
 \sum_{j\notin C}e_{j,\tau_j}\le e.
\end{equation}

\begin{lemma}[Simultaneous sampling]\label{lem:sample}
Draw $a_0$ uniform row addresses independently with replacement.
Each interval reports its integer label and which sample entries belong to its address set.
From these reports a rule either rejects or selects $C$ satisfying both budgets in \eqref{eq:good}.
For any fixed complete record the following hold with probability at least $1-\exp(-\Omega(n A^{-1/2}))$ over the sample.
\begin{enumerate}[label=\textnormal{(\alph*)}]
\item On $\mathcal G$ the rule makes a selection.
\item Every selection has $|V_C|\ge v$.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose the first budget-feasible $C$ in a fixed order for which at least $3a_0v/(2n)$ sample entries lie in $V_C$.
For each $C$ the sample count is binomial. The lower tail at success probability $2v/n$ and the upper tail at $v/n$ are bounded by $\exp(-\Omega(a_0v/n))$.
These are the worst endpoints by monotonicity. Take a union bound over $2^B$ choices,
using $a_0v/n=\Omega(nA^{-1/2})$ and $B=o(nA^{-1/2})$.
\end{proof}

\subsection{Factoring computations}

Here is the precise use of Lemma~\ref{lem:sample}.
On each input let the output bit and the interval records have a joint probability law. Include the output bit in the last record.
Suppose the output-signed expectation, restricted to any collection of complete records, is obtained by summing products
\begin{equation}\label{eq:products}
   c_q\prod_{j=1}^B a_{j,q,\tau_j}(x,y),
   \qquad |c_q|\le1,\qquad
   \sum_{\tau_j}|a_{j,q,\tau_j}(x,y)|\le1
\end{equation}
over the permitted records and at most $2^{2BS+2}$ values of $q$.
Thus, for each complete record the sum over $q$ equals its output-signed probability.
The scalar $c_q$ is independent of the input. The factors may be complex, but the labels of a record are fixed independently of $q$.
For a deterministic computation take $q$ to be the intermediate states and the output, run each interval from the specified start, and take the indicators of its path and endpoint.
The final interval need only check the output. There is at most one consistent local path for each input and start.
Randomized programs follow by fixing the coins.

Fix a sample, the reports from Lemma~\ref{lem:sample}, and an index $q$.
These restrictions are separate across intervals. If the rule selects $C$, sum inside each blue interval and multiply these sums to obtain $b$.
On the red intervals take products $r_\tau$ over the remaining record choices, retaining only tuples with $|V_C|\ge v$.
The latter test involves only red records for this fixed $C$.
Suppressing $q$ and relabelling red tuples, one has
\begin{equation}\label{eq:split}
 |b|\le1,\qquad R=\sum_\tau r_\tau,\qquad \sum_\tau |r_\tau|\le1 .
\end{equation}
For a sign $F$, suppose all these products satisfy $|\E F bR|\le 2^{-\lambda}$, with expectation over the original inputs, without conditioning on the reports.
Then the absolute correlation with the output is at most
\begin{equation}\label{eq:transfer}
 \Pr(\mathcal G^c)+\exp(-\Omega(n A^{-1/2}))
    +2^{2BS+2+B(a_0+\ceil{\log(n+1)})-\lambda}.
\end{equation}
Indeed reject also if the selected set has $|V_C|<v$.
The discarded probability, averaged over the independent sample, is bounded by the first two terms \emph{before} expanding in $q$.
The retained expectation has at most the stated number of products for each sample.
In particular the sample error is paid only once, even for a decomposition with complex coefficients.
The positive part of the exponent preceding $-\lambda$ is
$O(n A^{-5/16})$. In fact $BS=O(n A^{-7/8})$,
$B a_0=O(n A^{-5/16})$ and $B\log(n+1)=O(n^{1/8}\log(n+1))$ since $A\le n$.
For classical paths Lemma~\ref{lem:choice} makes $\Pr(\mathcal G^c)=0$.

\section{Correlation from a Gram moment}\label{sec:moments}

Let $Q$ have the separation property, let $r=8\ell$, and let $u=\floor{n2^{-\ell}}$ with $u/\ell\to\infty$.
We first handle an arbitrary sum \eqref{eq:split}.
A degree bound on a set of variables always means a bound after fixing every other variable to arbitrary values.

\begin{lemma}[Changing omitted sets]\label{lem:moment}
Suppose $b$ has Fourier degree below $\delta m/(2r)$ in $y$.
For each $\tau$ suppose $r_\tau$ has degree at most $u/256$ on a specified set $V_\tau$ of at least $u$ row coordinates.
Under \eqref{eq:split}, for $\ell$ sufficiently large,
\begin{equation}\label{eq:matrixbound}
 \copyeq{abs(E chi_f b R) <= 2^(-u/4)}
 {\left|\E\chi_f b R\right|\le 2^{-u/4}} .
\end{equation}
\end{lemma}
\begin{proof}
For a uniform $u$-subset $U$ of $[n]$ set
\[
 \copyeq{R_U = sum_(tau with U subset V_tau) binom(n,u) r_tau / binom(|V_tau|,u), W = binom(n,u) <= 2^((ell+3) u).}{R_U=\sum_{\tau:U\subseteq V_\tau}
       \frac{\binom nu}{\binom{|V_\tau|}u}\,r_\tau,\qquad
 W=\binom nu\le 2^{(\ell+3)u}.}
\]
Pointwise, $\E_U R_U=R$, $\E_U|R_U|\le1$, and $|R_U|\le W$.
The dependence of each summand on $x_U$ has degree at most $u/256$.
For fixed $U$, exterior $a$ and $J\subseteq U$ let
\[
 b_J(y)=\E_{x_U}\chi_f(x,y)b(x,y)(-1)^{\sum_{i\in J}x_i}.
\]
In the expansion of $\E_y|b_J(y)|^{2r}$ there are $2r$ independent rows, with $r$ of the factors conjugated.
If their Gram sum is nonzero, the product of the signs is a character of weight at least $\delta m$ in $y$.
The rest of the integrand has degree strictly below $\delta m$, so the contribution is zero by orthogonality.
The other terms have modulus at most one. Lemma~\ref{lem:gram} gives
\begin{equation}\label{eq:high}
 \E_y|b_J(y)|^{2r}\le2^{2r+r^2-ru}.
\end{equation}

Order $U$ increasingly so that the same index subsets of $[u]$ label coefficients for all $U$.
Let $c_J$ be the corresponding Fourier coefficient of $R_U$ in $x_U$.
For each $U,a,y$, orthogonality gives
$\E_{x_U}\chi_f bR_U=\sum_J b_J c_J$.
No conjugation is needed here since the Walsh basis is real and the product on the left is bilinear.
Also $|c_J|\le\E_{x_U}|R_U|$, whence $\E_{U,a,y}|c_J|\le1$ and $|c_J|\le W$.
Hence H\"older's inequality in $(U,a,y)$ gives
\[
 \copyeq{abs(E b_J c_J) <= (2^(2r + r^2 - r u) W)^(1/(2r)).}{|\E b_Jc_J|\le
 \left(2^{2r+r^2-ru}W\right)^{1/(2r)}.}
\]
Here $\E|c_J|^{2r/(2r-1)}\le W^{1/(2r-1)}$ uses the average absolute bound, saving the full cost of specifying $U$.
There are at most $2^{uH_2(1/256)}\le 2^{u/16}$ possible indices.
Summing, the base-two logarithm of the bound is at most
\[
 \frac u{16}+1+\frac r2-\frac u2+\frac{(\ell+3)u}{2r}\le-\frac u4
\]
for the stated range. This proves \eqref{eq:matrixbound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}\ref{it:random}]
First take any scale $A$ as in \eqref{eq:scale} and $T\le kn$.
Use $\ell=\floor{L/4}$, $\gamma=1/32$ and $C_0>16/\delta$.
Then $u\asymp n A^{-1/4}$, $r\le2L$ and $v\ge u$ for large $A$.
For a fixed boundary record, a classical interval path contributes a product of at most $w_j$ literal indicators.
Restricting or summing paths keeps this degree bound.
The blue product has $y$-degree at most $b_0$ and each red term ignores $V_C$.
Lemma~\ref{lem:moment} applies in \eqref{eq:transfer} with $\lambda=u/4$.
We have proved, uniformly in the coins,
\begin{equation}\label{eq:actual}
 \copyeq{T <= n log A / (128 log log A) implies abs(cor(f,B)) <= exp(-c n A^(-1/2))}
 {T\le\frac{n\log A}{128\log\log A}\quad\Longrightarrow\quad
 |\cor(f,\bp)|\le \exp(-c n A^{-1/2})}.
\end{equation}
Now take $A=P^\eps$. Since $\log\log A\le\log\log P$, the allowed time covers \eqref{eq:random}.
\end{proof}

The randomized lower bound at any fixed advantage also holds for the expected number of probes on uniform inputs, up to a constant depending on the advantage.
If the advantage is $\eta$ and the mean is $\bar T>0$, truncate at $\ceil{2\bar T/\eta}$ probes.
By Markov's inequality the advantage drops by at most $\eta/2$, and two absorbing output states increase the space by at most two bits.
Apply the worst-case bound to this truncation.

In particular, for polynomial width the bound rules out $o(n\log n/\log\log n)$ probes even to obtain any fixed advantage on independent fair bits.
For time of this smaller order the correlation is at most $\exp(-n^{1-\zeta})$ for each fixed $0<\zeta<1$, by taking $\eps$ sufficiently small.
The high moment was needed for programs with many possible omitted sets. For a single fixed set, the factor $W$ in the proof disappears.

\section{Nondeterministic walks and ordered certificates}\label{sec:nbp}

We now prove Theorem~\ref{th:main}\ref{it:nondet}.
There is no normalized path measure in this problem.
One can choose a canonical local witness, but the fact that earlier witnesses failed may reveal more than the literals in the chosen witness.
We begin with the precise information this choice can convey.

\subsection{One large intersection of disjunctions}

Suppose, towards a contradiction, that $T\le kn$ where
\begin{equation}\label{eq:np}
 k=\floor{c_*\sqrt{\ln D}/\ln\ln D},\quad K=k+2,\quad
 B=K^{30},\quad r_*=\ceil{BK^{-10}},\quad w=\ceil{kn/B}.
\end{equation}
Here $D$ is from \eqref{eq:defD} and $c_*>0$ will be a sufficiently small absolute constant.
The symbols $k,B$ are local to this proof. Split the integer $T$ into $B$ nonnegative budgets as evenly as possible.
For each pair of boundary states in an interval, list all consistent conjunctions of literals arising from walks between them within its budget.
This is a finite list after repetitions of the same conjunction are removed, even with free cycles.
Order the list arbitrarily once and for all. Each term contains at most $w$ distinct variables.
Allow the empty walk at a state. Every walk of length at most $T$ can be cut to fit these budgets, and concatenating local witnesses stays within $T$.

For some fixed sequence of intermediate states the set $\mathcal A$ satisfying all $B$ lists has
\begin{equation}\label{eq:density}
 \Delta=N-\log|\mathcal A|\le\beta+(B-1)\log s\le Bn/D.
\end{equation}
Indeed there are at most $s^{B-1}$ sequences. Every point of $\mathcal A$ has the same $f$-value.
Let $(X,Y)$ be uniform on $\mathcal A$, and let $T_j$ denote the index of the first true term in list $j$.
The random variables $T_j$ are determined by $(X,Y)$ alone. We never reselect them after disclosing information.
Let $D_j$ be the set of row positions occurring in that term and $d_i=|\{j:i\in D_j\}|$.
In particular $\sum_i d_i\le Bw\le kn+B$.

\subsection{An ordered-certificate inequality}

Entropies and relative entropies are in bits.
For a tuple $J$ of first true terms write $D(J)$ for the union of their coordinate sets, restricted to the variables under consideration.
Extra variables may be held fixed.
The following bound uses the triangular structure of private certificates as in~\cite[Lemma~8]{XH}.
When restricting the variables, keep the original indices and order. An incompatible term is false, and a compatible term keeps only its unfixed literals. Even if terms coincide, the first true index is unchanged on every completion.
The degree cost here is the average size of the union, and the conclusion controls conditional biases for a general law.

\begin{lemma}\label{lem:ordered}
Let $Z$ have any law on $\{0,1\}^m$ supported on points satisfying every list in a fixed collection.
For its tuple $J$ of first true terms,
\begin{equation}\label{eq:bias}
 \copyeq{sum_i E abs(Pr(Z_i=1 given J)-1/2) <= E |D(J)| + sqrt((ln 2) m (m-H(Z))/2)}
 {\sum_{i=1}^m \E\left|\Pr(Z_i=1\mid J)-\frac12\right|
 \le \E|D(J)|+\sqrt{\frac{\ln 2}{2}\,m(m-\Ent(Z))}} .
\end{equation}
\end{lemma}
\begin{proof}
First let $Z$ be uniform on a set $\mathcal L$.
Order the nonempty classes of $J$ in decreasing lexicographic order.
The product of the selected literal indicators, with duplicates removed, is one throughout its class and zero in every earlier class.
Indeed at the first differing list the earlier class has a larger first true index.

Within a class query the coordinates in order, assigning the less frequent value at each node to the right child, breaking ties arbitrarily.
List the leaves left first. For a leaf $z$ multiply the product of selected literals by the literals at its right turns.
The resulting polynomial is one at $z$ and zero on all preceding points. Its multilinear degree is at most $|D(J(z))|+r(z)$ where $r(z)$ counts right turns.
The evaluation matrix is triangular with nonzero diagonal.
Expand each row into monomial evaluation vectors. By multilinearity of the determinant, some selection of one monomial per row still has nonzero determinant.
All selected monomials are therefore distinct.

Let $W$ be the support vector of the monomial assigned to $Z$.
Then $\Ent(W)=\log|\mathcal L|=\Ent(Z)$.
Subadditivity and $1-H_2(t)\ge 2(t-1/2)^2/\ln2$ give
\[
 \E \wt(W)\ge \frac m2-\sqrt{(\ln2)m(m-\Ent(Z))/2}.
\]
At each coordinate the expected number of right turns there is at most the expected minority probability given $J$, since refining the conditioning can only reduce this average.
Using $\wt(W)\le|D(J)|+r(Z)$ gives \eqref{eq:bias}.

For an arbitrary law take $a$ independent copies, with the lists repeated on disjoint coordinates, and condition on the empirical type of the $a$ whole words.
Each conditional law is uniform. Revealing the type in addition to the tuple of records can only increase the average absolute biases.
Before the type is given, the left side and the expected support size both scale by $a$.
The conditional entropy averaged over types is $a\Ent(Z)-\Ent(\text{type})$, where $\Ent(\text{type})\le 2^m\log(a+1)$.
Apply concavity of the square root, divide by $a$ and let $a\to\infty$ with $m$ fixed.
\end{proof}

\subsection{Making the remaining bits fair}

Let $R$ be side information specifying a set $S_0\subseteq[n]$, the column $Y$ and all $X_i$ off $S_0$.
Use $p_i=\Pr(X_i=1\mid R)$ and put
\begin{equation}\label{eq:variance}
 v_0=\E\sum_{i\in S_0}4p_i(1-p_i),\qquad
 d_0=\E\sum_{i\in S_0}H_2(p_i)-\Ent(X_{S_0}\mid R).
\end{equation}
The vector on a random set is taken in increasing order. The second quantity is the conditional total correlation. It is the average relative entropy from the product of the conditional marginals.

\begin{lemma}[Thinning]\label{lem:thin}
Set $\rho_i=X_i(1-p_i)+(1-X_i)p_i$.
For $0<\xi\le1$, given $R,X$ select each $i\in S_0$ independently with probability $\xi\rho_i$.
Write $U$ for the selection and $K_0=(R,U,X_{S_0\setminus U})$.
Then
\begin{equation}\label{eq:thin}
 \copyeq{E |U| = xi v_0/2, E |U| - H(X_U given K_0) <= d_0}
 {\E|U|=\xi v_0/2,\qquad \E|U|-\Ent(X_U\mid K_0)\le d_0}.
\end{equation}
\end{lemma}
\begin{proof}
The conditional selection probability averaged over $X_i$ is $2\xi p_i(1-p_i)$.
Under the conditional product law followed by the same selection, the two values of a selected bit have equal joint mass $\xi p_i(1-p_i)$.
Thus given $K_0$ the selected bits under that law are independent and fair.
The chain rule for relative entropy, first for adjoining $U$ and then for disclosing $K_0$, proves the second assertion.
\end{proof}

\begin{lemma}[Variance drop]\label{lem:drop}
After disclosing a further tuple $J$ of first true terms, let $p_i'=\Pr(X_i=1\mid R,J)$ and define $v_0'$ as in \eqref{eq:variance} with $p_i'$.
The choice of lists can be fixed by $R$. Then
\begin{equation}\label{eq:drop}
 \copyeq{v_0 - v_0' <= 4 E sum_(i in S_0 intersect D(J)) rho_i + 2 sqrt((ln 2) v_0 d_0)}
 {v_0-v_0'\le4\E\sum_{i\in S_0\cap D(J)}\rho_i+
                         2\sqrt{(\ln2)v_0d_0}}.
\end{equation}
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:thin} with $\xi=1$ and apply Lemma~\ref{lem:ordered} to the unfixed bits given $K_0$.
The fresh selection coins are independent of the chosen terms given $R,X$, so
$\E|U\cap D(J)|=\E\sum_{i\in S_0\cap D(J)}\rho_i$.
After averaging and using Cauchy--Schwarz the left side of \eqref{eq:bias} is at most
\[
 \E\sum_{i\in S_0\cap D(J)}\rho_i+\tfrac12\sqrt{(\ln2)v_0d_0}.
\]
For each $i\in S_0$, discard everything in $(K_0,J)$ except $(R,J)$ and the event of its own selection.
This cannot increase the expected bias weighted by the selection indicator.
Given $R,J$, put $p=p_i$, $b=p_i'$ and $c=b(1-p)+(1-b)p$. The weighted bias is
$|b(1-p)-c/2|=|b-p|/2$, also when $c=0$.
Finally $p_i'-p_i$ has conditional mean zero given $R$, and lies in $[-p_i,1-p_i]$.
Its two parts have equal conditional means, so its second moment is at most half its first absolute moment.
The variance identity $v_0-v_0'=4\E\sum_{i\in S_0}(p_i'-p_i)^2$ now proves \eqref{eq:drop}.
\end{proof}

The coefficient $4$ cannot be reduced in this one-step inequality.
On $m$ independent fair bits use the list $X_1=1,\ldots,X_m=1$ followed by an empty term.
The expected number of determined bits is $2(1-2^{-m})$, which equals the variance drop.
Here $d_0=0$ and the expected sum of selected weights in \eqref{eq:drop} is $(1-2^{-m})/2$.
In particular, counting just the variables in the chosen term misses all the preceding failed tests.

\section{Side information at several strengths}\label{sec:channel}

If all hidden coordinates were almost fair and independent, Lemma~\ref{lem:drop} would charge only the new visits.
Simply hiding a small random subset controls dependence on average but can leave highly biased marginals.
We use a finite channel with several likelihood ratios. Its weights allow the correlation between the remaining uncertainty and the number of visits to be estimated by H\"older's inequality.

\subsection{One coordinate}

Fix an integer $H\ge1$ and $0<\alpha\le1/4$. For $1\le u\le H$ set
\begin{equation}\label{eq:weights}
 \copyeq{w_0 = 1, w_u = alpha 2^(alpha u), w_(-u) = alpha 2^(-(1-alpha) u), kappa = 1 / sum_(u=-H)^H w_u.}{w_0=1,\qquad w_u=\alpha 2^{\alpha u},\qquad
 w_{-u}=\alpha 2^{-(1-\alpha)u},\qquad
 \kappa=\bigg(\sum_{u=-H}^H w_u\bigg)^{-1}.}
\end{equation}
For $0<z\le\kappa$, the channel on a bit $b$ gives the mark $u$ with probability $z w_{(2b-1)u}$ and otherwise reveals the bit exactly.
Marks are distinguished from exact revelations. The chance of a mark is $p=z/\kappa$ independently of $b$.
With prior probability $q$ for one, put $A_u=q w_u$, $B_u=(1-q)w_{-u}$, and define
\[
 \copyeq{F(q) = sum_(u=-H)^H 4 A_u B_u / (A_u+B_u), G(q) = sum_(u=-H)^H (A_u+B_u) H_2(A_u/(A_u+B_u)).}{F(q)=\sum_{u=-H}^H\frac{4A_uB_u}{A_u+B_u},\qquad
 G(q)=\sum_{u=-H}^H(A_u+B_u) H_2\left(\frac{A_u}{A_u+B_u}\right).}
\]
These are the expected normalized variance and entropy after observing the channel, each divided by $z$.

\begin{lemma}\label{lem:channel}
With absolute constants independent of $H,\alpha,q$,
\begin{align}
 \kappa&\asymp 2^{-\alpha H},\qquad
 4q(1-q)\le F(q)\le C\min(q,1-q)^{1-\alpha},\label{eq:channelF}\\
 G(q)&\le\copyeq{(C / alpha) (F(q) + 2^(-(1-alpha) H))}{\frac C\alpha\big(F(q)+2^{-(1-\alpha)H}\big)}.\label{eq:channelG}
\end{align}
For $b\in\{0,1\}$ let $\psi_b=\psi_b(q)$ be the expectation of $\rho/\kappa$ conditional on the bit being $b$ and receiving a mark, where $\rho$ is the posterior probability of the opposite value. Then
\begin{equation}\label{eq:holder1}
 q \psi_1=(1-q)\psi_0=F(q)/4,\qquad
 \copyeq{(q psi_1^(1/alpha) + (1-q) psi_0^(1/alpha))^alpha <= C}{\big(q \psi_1^{1/\alpha}+(1-q)\psi_0^{1/\alpha}\big)^\alpha\le C}.
\end{equation}
Values at null conditioning events can be taken as zero.
\end{lemma}

\begin{proof}
The first estimate follows from $1+\alpha\sum_{u=1}^j 2^{\alpha u}\asymp 2^{\alpha j}$ and the bounded negative tail.
The term $u=0$ alone gives the lower bound on $F$.
Take $0<q\le1/2$ by symmetry, and set $u_0=\log((1-q)/q)$.
The ratio $A_u/B_u$ equals $2^{u-u_0}$.
Writing $m_u=\min(A_u,B_u)$, the variance summand lies between $2m_u$ and $4m_u$, while the entropy summand is at most $C m_u(1+|u-u_0|)$ by the binary entropy formula.

Put $J=\min(H,\floor{u_0})$. For $0\le u\le J$ the sum of $m_u$ is comparable to $q2^{\alpha J}$.
The negative tail contributes $O(q)$, and for $J<H$ the positive tail is bounded by $C\alpha(1-q)2^{-(1-\alpha)u_0}$.
This gives $F(q)\asymp q2^{\alpha J}$ and the upper bound in \eqref{eq:channelF}.
For the weighted sums, on $1\le u\le J$ use
\[
 \alpha\sum_{u=1}^J 2^{\alpha u}(1+u_0-u)
 \le C 2^{\alpha J}(1/\alpha+u_0-J)
\]
by summing the geometric series and its first moment backwards.
The range $u\le0$ contributes $O(q(1+u_0))$, bounded by the same expression times $Cq$ since $J\le C2^{\alpha J}/\alpha$.
The tail above $u_0$ has bounded mean excess.
For $u_0>H$ use $q2^{\alpha H}(1+u_0-H)\le C 2^{-(1-\alpha)H}$.
This proves \eqref{eq:channelG}.
For $0<q<1$, the conditional law of a mark given bit one gives
$q\psi_1=\sum_u A_u B_u/(A_u+B_u)=F(q)/4$.
The other identity follows by symmetry.
Thus $\psi_1\le C q^{-\alpha}$ and $\psi_0\le C(1-q)^{-\alpha}$, giving the indicated norm bound after enlarging the constant. The endpoints follow directly.
\end{proof}

\subsection{The entropy derivative}

Independently of $(X,Y)$ choose a uniform $j$-subset $I$ of the $B$ intervals.
Run the channel independently on each $X_i$.
Let $S_0$ be the marked set and let $R$ consist of $Y$, $I$, the selected terms $(T_l)_{l\in I}$ and every channel output.
For this side information normalize \eqref{eq:variance} by
\[
 V_j=\frac{v_0}{nz},\qquad
 a_j=\frac{\Ent(X_{S_0}\mid R)}{nz},\qquad b_j=\frac{d_0}{nz}.
\]
Dependence on $(z,\alpha)$ is implicit, and $H$ is fixed.
With the channel at $i$ omitted, let $q_i$ be the conditional probability that $X_i=1$.
Then $V_j$ is the average of $\E F(q_i)$ over $i$, and $a_j+b_j$ is the average of $\E G(q_i)$.
In particular,
\begin{equation}\label{eq:entbound}
 0\le V_j\le C,\qquad a_j+b_j\le (C/\alpha)(V_j+2^{-(1-\alpha)H}).
\end{equation}

\begin{lemma}\label{lem:deriv}
For fixed $j,H$, $V_j$ is nondecreasing as $z$ or $\alpha$ increases in the allowed range.
At fixed $\alpha$ one has
\begin{equation}\label{eq:deriv}
 \copyeq{d a_j / d ln z = b_j}{\frac{\dd a_j}{\dd\ln z}=b_j}.
\end{equation}
\end{lemma}
\begin{proof}
For either input all mark probabilities are nondecreasing in each parameter.
Keep the old marks and split a portion of the exact revelations, according to the revealed bit, among the marks to obtain the new channel.
Thus outside coordinate $i$ the new information is a randomized function of the old.
The function $F$ is concave in $q$, since $AB/(A+B)$ is concave in $(A,B)$ on the positive quadrant, as follows by differentiation.
In this coupling $q_i^{\rm new}$ is the conditional expectation of $q_i^{\rm old}$ given the new side information with coordinate $i$ omitted.
At $i$ the summands of $F$ are nondecreasing in both weights and the factor $z$ has already been divided out.
Thus
\[
 \E F_{\rm new}(q_i^{\rm new})\ge \E F_{\rm old}(q_i^{\rm new})
 \ge \E F_{\rm old}(q_i^{\rm old})
\]
by conditional Jensen. Averaging over $i$ proves the normalized monotonicity.

For the derivative, generate an auxiliary mark with probabilities $\kappa w_{(2b-1)u}$ at every position in advance, then hide each bit independently with probability $p=z/\kappa$.
A mark at a revealed bit gives no extra information.
Write $J(p)=\Ent(X\mid R)$, which equals $\Ent(X_{S_0}\mid R)$.
For a deterministic hidden set $A$, write $J_A$ for the conditional entropy with that choice, averaging over everything else. Given $i$, let $A$ select the other positions independently with probability $p$. Differentiation of the product weights gives
\[
 J'(p)=\sum_i \E_A\big[J_{A\cup\{i\}}-J_A\big].
\]
Under the coupling with auxiliary marks, revealing $X_i$ adds precisely that bit to the information. Its mark, conditional on the bit, carries no information about the remaining string.
The entropy chain rule therefore identifies the difference with the conditional entropy of $X_i$ when hidden.
Multiplying by its hiding probability gives $pJ'(p)=\E\sum_{i\in S_0}H_2(p_i)$.
Since $p$ is proportional to $z$, the derivative of $J(p)/(nz)$ with respect to $\ln z$ equals $(pJ'(p)-J(p))/(nz)=b_j$.
\end{proof}

\subsection{Adding intervals}

Fix an absolute $C_*$ large enough that $\ln(C_*/V_j)\ge1$ whenever $V_j>0$.
Use $\sigma=\ln(B/(B-j))$ for progress through the intervals.

\begin{lemma}\label{lem:step}
For $0<j<B$, $V=V_j>0$, $\mathcal L=\ln(C_*/V)$, $b=b_j$ and $t=h/(B-j)$ with $0\le h\le B-j$,
\begin{equation}\label{eq:step}
 \copyeq{V_(j+h) >= V (1 - 2 t mathcalL / ((1-alpha) sigma) - 2 sqrt((ln 2) b/V))}
 {V_{j+h}\ge V\left(1-\frac{2t\mathcal L}{(1-\alpha)\sigma}
                        -2\sqrt{(\ln2)b/V}\right)}.
\end{equation}
\end{lemma}
\begin{proof}
Use a uniform coordinate $i$ and condition on $i\in S_0$, denoting this expectation by $\E_*$. Set $W=\rho_i/\kappa$ under that law.
For a realized posterior $p_i$ the conditional mean of $\rho_i$ is $2p_i(1-p_i)$.
Since $\Pr[i\in S_0]\kappa=z$ and $\rho_i=0$ at a revelation, $\E_* W=v_0/(2nz)=V/2$.
If $I$ hits any interval whose first term uses $i$, the revealed term determines its bit and $W=0$.
Let $E_i$ be the event of no hit.
For fixed $(X,Y),i$ the chance of $E_i$ is
\[
 \copyeq{binom(B-d_i,j) / binom(B,j) <= (1-j/B)^d_i = exp(-sigma d_i).}{\frac{\binom{B-d_i}j}{\binom Bj}\le (1-j/B)^{d_i}=e^{-\sigma d_i}.}
\]
The ratio is zero when the numerator has fewer than $j$ available elements.

Condition first on $i,I,Y$, the disclosed terms and all channel outputs except that at $i$. Conditioning on $i\in S_0$ leaves the prior $q_i$ unchanged since marking has constant probability.
If the entire input is now specified, the conditional mean of $W$ over the remaining mark is $\psi_{X_i}(q_i)$ from \eqref{eq:holder1}.
Both $d_i$ and $E_i$ are determined before this mark.
We can thus substitute $\psi_{X_i}=\psi_{X_i}(q_i)$ for $W$ in the weighted expectation, keeping the no-hit indicator.
Apply H\"older, using \eqref{eq:holder1} under the first conditioning and the no-hit bound under fixed $(X,Y),i$, to obtain
\begin{equation}\label{eq:weighted}
 \copyeq{E_* W exp((1-alpha) sigma d_i) <= (E_* psi_(X_i)^(1/alpha))^alpha (E_* 1_(E_i) exp(sigma d_i))^(1-alpha) <= C}{\E_* W e^{(1-\alpha)\sigma d_i}
 \le \big(\E_* \psi_{X_i}^{1/\alpha}\big)^\alpha
       \big(\E_* \ind_{E_i} e^{\sigma d_i}\big)^{1-\alpha}
 \le C} .
\end{equation}
There is no independence assumption between $d_i$ and the posterior.
Jensen's inequality with density $2W/V$ yields
$\E_* Wd_i\le V\mathcal L/(2(1-\alpha)\sigma)$ for $C_*\ge2C$.

Add a uniform $h$-subset of the unselected intervals. The new union is uniform of size $j+h$.
Conditional on the input and $I$, the chance of a new hit is at most $t d_i$.
The extra information on which indices were added before seeing their terms does not change the conditional law of $X$.
The old and new subsets can be distinguished after the addition without changing the posterior given the union and its terms, since the order is independent.
Consequently the first loss in \eqref{eq:drop} divided by $nz$ is at most $4t\E_* W d_i$, and the second is $2\sqrt{(\ln2)Vb}$.
This proves \eqref{eq:step}.
\end{proof}

\section{Retaining uncertainty until few intervals remain}\label{sec:schedule}

We show how to use \eqref{eq:step} repeatedly without accumulating a large error from dependence.
The aim is to expose all but $r_*$ intervals and still leave many nearly independent bits, in the sense of Lemma~\ref{lem:thin}.
The square in the next choice of scale comes from the coefficient $2$ of $t\mathcal L/\sigma$ in \eqref{eq:step}.

\begin{proposition}\label{prop:schedule}
For any sufficiently small fixed $\eta_*>0$ one can choose $c_*$ in \eqref{eq:np} so that for all sufficiently large $D$, at $j_*=B-r_*$ some channel has
\begin{equation}\label{eq:terminal}
 \copyeq{z >= D^(-1/2), V_(j_*) >= D^(-1/10), b_(j_*) <= eta_* V_(j_*)}
 {z\ge D^{-1/2},\qquad V_{j_*}\ge D^{-1/10},\qquad b_{j_*}\le\eta_* V_{j_*}} .
\end{equation}
\end{proposition}

\begin{proof}
Put $M_0=(K\ln K)^2$, $H=\ceil{C_1 M_0}$ and $z_0=D^{-1/2}$.
Here $C_1$ is a large fixed constant. After choosing it, take $c_*$ small.
Since $M_0=O(c_*^2\ln D)$ for large $D$, \eqref{eq:channelF} ensures
$\inf_{0<\alpha\le1/4}\kappa\ge D^{-1/10}$.
We may therefore increase $\ln z$ from $\ln z_0$ by at least $(2/5)\ln D$ for every $\alpha$ used below.

\paragraph{Initialization.}
At $j=0$ compare the law on $\mathcal A$ with the uniform law on all $N$ bits, through the same channel and with $Y$ disclosed.
The relative entropy is initially $\Delta$.
Under the reference law the conditional row bits are independent, and those marked $0$ are fair.
The chain rule and subadditivity of entropy show that $d_0\le\Delta$ in \eqref{eq:variance}, and that the sum of the expected marginal divergences on bits marked $0$ is at most $\Delta$.
There are $nz_0$ such bits in expectation. Since $4p_i(1-p_i)=1-4(p_i-1/2)^2$, this gives
\[
 V_0\ge 1-2(\ln2)\Delta/(nz_0),\qquad b_{j=0}=d_0/(nz_0)\le\Delta/(nz_0)=o(1).
\]
Here $\Delta/(nz_0)\le B/\sqrt D$.
Take $j_0=\floor{c_0 B/K}$ for a small constant $c_0>0$.
With no previous terms exposed, the probability that a uniform marked position is hit is at most
$(j_0/B)(kn+B)/n\le 2c_0$.
Integrate over its own mark first, as in \eqref{eq:weighted}.
The weighted probability $\E_*[W\ind_{\rm hit}]$ is at most $C(2c_0)^{1-\alpha}$ by \eqref{eq:holder1}.
In detail, before the disclosure \eqref{eq:drop} gives
\[
 V_0-V_{j_0}\le 4 C(2c_0)^{1-\alpha}+2\sqrt{(\ln2)V_0 b_{j=0}}.
\]
Since $1-\alpha\ge 3/4$, we can choose $c_0$ independently of $\alpha$ so that $V_{j_0}\ge1/2$ for large $D$.

\paragraph{The schedule.}
Write $\sigma_0=\ln(B/(B-j_0))\asymp 1/K$ and $\sigma_*=\ln(B/r_*)\asymp\ln K$.
For $\sigma_0\le\sigma\le\sigma_*$ use
\begin{equation}\label{eq:epsilon}
 \begin{gathered}
 \epsilon(\sigma)=\epsilon_0(\sigma/\sigma_*)^{1/4},\qquad
 \alpha(\sigma)=\epsilon(\sigma),\qquad
 \eta(\sigma)=c_1\epsilon(\sigma)^4,\\
 \copyeq{E(sigma) = ln(2 C_*) (sigma/sigma_0)^2 exp(400 (epsilon(sigma) - epsilon(sigma_0)))}{E(\sigma)=\ln(2C_*)(\sigma/\sigma_0)^2
       \exp\big(400(\epsilon(\sigma)-\epsilon(\sigma_0))\big)}.
 \end{gathered}
\end{equation}
Choose $0<\epsilon_0\le1/100$ and $c_1>0$ with $2\sqrt{(\ln2)c_1}\le1$ and $c_1\epsilon_0^4\le\eta_*$.
Use the indicated $\alpha$ starting at $j_0$.
At each stage increase $z$, holding $\alpha$ fixed, until $b_j\le\eta V_j$.
Stop provisionally at the common upper endpoint $\inf_\alpha\kappa$ if necessary.
All quantities are continuous in $z$. We show below that the endpoint never forces a stop.

For $j<j_*$ put $r_0=B-j$, $\epsilon=\epsilon(\sigma)$, and advance by
\[
 h=\min\left\{r_0-r_*,\ \floor{r_0\epsilon\sigma/E(\sigma)}\right\}.
\]
Increase $\alpha$ to its value at the new stage. When $j=j_*$ make just the final adjustment of $z$.

\paragraph{Controlling the loss.}
Before each advance we maintain $\mathcal L=\ln(C_*/V_j)\le E(\sigma)$.
This holds initially and improves during each adjustment by Lemma~\ref{lem:deriv}.
We have $E(\sigma_*)=O(M_0)$, $r_0\ge K^{20}$,
$\epsilon\gg (K\ln K)^{-1/4}$ and $\sigma\gg1/K$, so the number inside the floor tends uniformly to infinity.
For $t=h/r_0$, $x=tE(\sigma)/\sigma$ lies between $\epsilon/2$ and $\epsilon$ except possibly at the final advance.
After the adjustment, $2\sqrt{(\ln 2)b_j/V_j}\le 2\sqrt{(\ln 2)c_1}\,\epsilon^2\le\epsilon^2$.
For every nonfinal advance, by \eqref{eq:step} the increase in $\mathcal L$ is at most
\begin{equation}\label{eq:advance}
 \copyeq{-ln(1 - 2x/(1-epsilon) - epsilon^2) <= (2 + 100 epsilon) x <= E(sigma') - E(sigma), sigma' = sigma - ln(1-t)}{-\ln\left(1-\frac{2x}{1-\epsilon}-\epsilon^2\right)
 \le (2+100\epsilon)x\le E(\sigma')-E(\sigma),
 \qquad \sigma'=\sigma-\ln(1-t)}.
\end{equation}
For the first inequality use $-\ln(1-y)\le y+2y^2$ for $0\le y\le1/2$ and $\epsilon^2\le2\epsilon x$.
For the second use $E'(\sigma)=(2+100\epsilon)E(\sigma)/\sigma$, which is increasing, and $\sigma'-\sigma\ge t$.
Increasing $\alpha$ cannot decrease $V_j$.
The final possibly shorter advance costs at most $O(\epsilon_0)$ directly from the logarithm.
Thus $\mathcal L\le C_2 M_0$ throughout, with $C_2$ independent of $C_1,c_*$.
Fix $C_1$ large enough that $2^{-(1-\alpha)H}\le V_j$ throughout this range.
This order of choices is possible because the loss estimate used only the uniform constants of Lemma~\ref{lem:channel}.

\paragraph{Total length of the adjustments.}
Within one adjustment let $v_1,v_2$ be the initial and final values of $V_j$.
By \eqref{eq:entbound} we have $a_j\le C'V_j/\alpha$.
Until the desired inequality holds, \eqref{eq:deriv} gives
\[
 \frac{\dd a_j}{\dd\ln z}>\eta\max\{v_1,\alpha a_j/C'\}.
\]
Bound the resulting integral from above by extending its range in $a_j$ to $[0,C'v_2/\alpha]$ and splitting at $C'v_1/\alpha$.
The length in $\ln z$ is bounded by
\begin{equation}\label{eq:cost}
 \copyeq{C' / (eta alpha) (1 + ln(v_2/v_1))}{\frac{C'}{\eta\alpha}\big(1+\ln(v_2/v_1)\big)}.
\end{equation}
This bound also holds for a provisionally truncated last adjustment.

Group the stages by $2^{-l-1}\sigma_*<\sigma\le2^{-l}\sigma_*$ for $l\ge0$.
In a nonempty group $E(\sigma)\asymp M_0 2^{-2l}\gg1$ and $\epsilon(\sigma)\asymp2^{-l/4}$.
Each nonfinal advance increases $E$ by at least $\epsilon$, and $\sigma'\le2\sigma$ since $t\le\epsilon\sigma/E(\sigma)$ and $E(\sigma)/\sigma$ is increasing from order $K$.
Hence the group has $O(M_0 2^{-2l}2^{l/4})$ stages, including any final adjustment.
The sum of $\ln(v_2/v_1)$ in that group is $O(M_0 2^{-2l})$.
In fact each adjustment decreases $\mathcal L$ by $\ln(v_2/v_1)$, and increasing $\alpha$ never increases $\mathcal L$.
Writing $N_l$ for the number of stages in the group and $\mathcal L_{\rm in}$ for its initial value, telescoping and using $\mathcal L\ge0$ give
\[
 \sum_{\text{group }l}\ln(v_2/v_1)
 \le \mathcal L_{\rm in}+O(N_l2^{-l/4})=O(M_0 2^{-2l}).
\]
Here the possibly shorter last advance belongs to a group with $\sigma'\!=\!\sigma_*\le 2\sigma$, so its loss also satisfies this estimate.
Using \eqref{eq:cost}, the sum over all groups is bounded by
\[
 \copyeq{sum_(l>=0) O(M_0 2^(-2l) 2^(6l/4)) = O(M_0).}{\sum_{l\ge0} O\big(M_0 2^{-2l}2^{6l/4}\big)=O(M_0).}
\]
Choose $c_*$ so small that this is less than $(2/5)\ln D$ and $\exp(-C_2M_0)\ge D^{-1/10}$.
The provisional stopping rule cannot intervene, which proves \eqref{eq:terminal}.
\end{proof}

\section{The final rectangle}\label{sec:rectangle}

Two precautions are needed at this point. The hidden row set depends on the input, so we must pay for its possible locations.
Also the column bits need not remain uniform after conditioning on the certificates. We will count large row sets under the original law on $\mathcal A$.

\subsection{Finding a row size}

Choose $\xi>0$ sufficiently small in terms of $\ell_0$ and $\delta$, as specified below. Fix $\eta_*\le\xi/200$ and apply Proposition~\ref{prop:schedule} with these constants fixed.
Thus the channel and $c_*$ are chosen before the row size is selected.
Apply Lemma~\ref{lem:thin} and let
\begin{equation}\label{eq:mu}
 \mu=\E|U|=\xi nzV_{j_*}/2\ge(\xi/2)nD^{-3/5},
 \qquad \mu-\Ent(X_U\mid K_0)\le\mu/100.
\end{equation}
Every term indexed by $I$ avoids $U$, since a bit determined by the information $R$ has $\rho_i=0$ almost surely.

Call the realized row light if its conditional point probability given $K_0$ is at most $2^{-|U|/2}$.
For fixed $K_0$ the other rows form a set of uniform mass at most $2^{-|U|/2}$.
If their conditional mass is $p_0$, binary relative entropy gives a lower bound $p_0|U|/2-1$ for the conditional entropy deficit.
Thus the contribution of these other rows to $\E|U|$ is at most $2+2\mu/100$.
Sizes below $\mu/4$ contribute at most $\mu/4$.
The contribution above $2\xi n$ is $o(\mu)$ since conditionally on $X,R$ the selection is dominated by $\operatorname{Bin}(n,\xi)$.
For some fixed integer $u$,
\begin{equation}\label{eq:light}
 \mu/4\le u\le 2\xi n,\qquad
 \Pr[|U|=u,\ \text{row light}]\ge\frac{\mu}{2n(n+1)}=2^{-o(u)} .
\end{equation}
Indeed $D\le n$ and $\mu\ge(\xi/2)n^{2/5}$.

Take $\ell=\floor{\log(n/u)}$, $r=8\ell$ and $v=\ceil{8/\delta}\,r u$.
The choice of $\xi$ ensures that for all $0<s\le 2\xi$,
$\floor{\log(1/s)}\ge\max(\ell_0,8)$ and
$8\ceil{8/\delta}\,s\log(1/s)\le1/2$.
Taking $s=u/n$ gives $u\le n2^{-\ell}$ and $v\le n/2\le m/2$.
We have
\begin{equation}\label{eq:smaller}
 \ell=O(1+\ln D),\qquad
 B+\Delta+r^2+\log(n+1)=o(u),\qquad
 \frac{r_* w}{m}\,r=o(1).
\end{equation}
For the middle estimate use $B=\poly(\ln D)$, $\Delta\le Bn/D$ and \eqref{eq:mu}.
For the last, $r_*w=O(nkK^{-10}+B)$ and $(1+\ln D)kK^{-10}=o(1)$.

Select a uniform $v$-subset $V$ of column positions independently of everything so far.
The terms in the $r_*$ remaining intervals together use at most $r_*w$ column positions.
Given any realization in \eqref{eq:light}, the probability that $V$ avoids all those positions is at least
\[
 (1-2r_* w/m)^v=2^{-o(u)}
\]
by sequential sampling and \eqref{eq:smaller}.
Thus the light row and both avoidance conditions occur together with probability at least $2^{-o(u)}$.

\subsection{Bounding that probability in two ways}

Fix $I,U,V$ and the two strings off $U,V$.
Let $\mathcal R\subseteq\F^U$ be the rows on which every list outside $I$ has a true term avoiding $V$.
Let $\mathcal C\subseteq\F^V$ be the columns on which every list in $I$ has a true term avoiding $U$.
Both sets are well defined without any choice of the opposite free string.
Their product is in $\mathcal A$ and is monochromatic. The event just obtained forces membership in this rectangle.

If $|\mathcal R|<2^{u/4}$, condition on $K_0,V$.
These data specify $I,U,x_{[n]\setminus U}$ and $y$ and hence the row set $\mathcal R$, while $V$ is independent of $(K_0,X)$.
The probability of a light realized row in $\mathcal R$ is at most $2^{-u/4}$.
No conditioning on avoidance in the remaining lists is needed.

For $|\mathcal R|\ge2^{u/4}$, first fix $I,U$ and $x$ off $U$.
With probability at least $1-2^{-6ru}$ over $V$, every nonzero product frequency $w$ from Definition~\ref{def:maps} meets $V$.
Indeed at most $2^{2ru}$ lists of rows must be checked, and a particular nonzero frequency misses $V$ with probability at most $(1-\delta)^v\le2^{-8ru}$.
This is simultaneous over all row sets and all $y$ off $V$.
For such $V$ and any fixed exterior, the $2r$-th moment over uniform $y_V$ of the sign averaged over $\mathcal R$ is at most $2^{2r+r^2}|\mathcal R|^{-r}$ by orthogonality and Lemma~\ref{lem:gram}.
Each column in $\mathcal C$ contributes one, so
\begin{equation}\label{eq:rect}
 \copyeq{|C| / 2^v <= 2^(2r+r^2-r u/4)}
 {\frac{|\mathcal C|}{2^v}\le2^{2r+r^2-ru/4}} .
\end{equation}

Now discard the requirements that the random procedure selected this $I,U$ and that the row is light.
For a fully uniform input and independent $V$, with the indices $I,U$ fixed, the large-row event of membership in the rectangle has probability at most
$2^{-6ru}+2^{2r+r^2-ru/4}$.
Passing back to the uniform law on $\mathcal A$ costs at most $2^\Delta$, since its density relative to the uniform law is $2^\Delta\ind_{\mathcal A}$.
There are at most $\copyeq{2^B binom(n,u)}{2^B\binom nu}$ pairs $I,U$. The independent set $V$ is still averaged over for each such pair.
A union bound for the selected indices gives the overall upper bound
\[
 \copyeq{2^(-u/4) + 2^(Delta+B) binom(n,u) (2^(-6 r u) + 2^(2r + r^2 - r u/4)) = 2^(-Omega(u)).}{2^{-u/4}
   +2^{\Delta+B}\binom nu
       \left(2^{-6ru}+2^{2r+r^2-ru/4}\right)
   = 2^{-\Omega(u)}.}
\]
Here $\copyeq{log binom(n,u) <= (ell+3) u}{\log\binom nu\le(\ell+3)u}$, whereas $ru/4=2\ell u$.
The exponent of the second large-row term is at most $-(\ell-3)u+o(u)$ by \eqref{eq:smaller}, and $\ell\ge8$.
This contradicts the lower bound $2^{-o(u)}$.
Theorem~\ref{th:main}\ref{it:nondet} follows.

\section{Local multiplicity and a fixed clause pattern}\label{sec:applications}

\subsection{A stronger bound under local multiplicity control}

A list may admit a useful representation even if there are many graph walks between its endpoints.
For a budget $w_j$, consider any nonnegative weighted sum of conjunction indicators of width at most $w_j$, zero where the list fails and between $1$ and $L_j$ inclusive where it succeeds.
The bound $L_j$ is to hold on all inputs and for every endpoint pair in interval $j$.
Ordinary lists of multiplicity at most $L_j$ give such representations.

\begin{proposition}\label{prop:local}
For either family of Theorem~\ref{th:main} take $A\le n$ tending to infinity and $T\le n\log A/(128\log\log A)$.
Use $B'\ge A^{1/8}$ nearly equal budgets summing to $T$.
If the stated representations exist for a sound program, then
\begin{equation}\label{eq:local}
 \copyeq{|A_T| / 2^N <= s^(B'-1) (product_j L_j) 2^(-c n A^(-1/4))}
 {\frac{|A_T|}{2^N}\le s^{B'-1}\left(\prod_{j=1}^{B'}L_j\right)2^{-c n A^{-1/4}}} .
\end{equation}
\end{proposition}
\begin{proof}
Fix the endpoints. Expand the product of the weighted sums into tuples of terms.
Each enabled tuple has at most $T$ row occurrences after literal repetitions within a term are removed.
Any term with positive weight has width at most the corresponding budget. The proof of Lemma~\ref{lem:choice} gives probability at least $p^k/4$ for a budget-feasible blue choice leaving at least $2v$ positions outside the red terms. Indeed on failure under the budget the count is below $2v=o(np^k)$.
Here $k,p$ are those of that lemma, $\gamma=1/32$ and $C_0>16/\delta$.
Average the nonnegative mass of retained tuples on uniform inputs and fix a coloring retaining at least this fraction of the total mass.

Divide the factor of each list by $L_j$. Sum freely on the blue side and retain on the red side only tuples with at least $2v$ untouched positions.
This gives \eqref{eq:split}. On the support of the product the sign of $f$ is constant by soundness.
Thus Lemma~\ref{lem:moment} with $\ell=\floor{(\log A)/4}$ bounds the retained normalized mass by $2^{-u/4}$.
Undo the normalization and absorb $4p^{-k}=2^{O(\log A)}$ into the exponent.
The original product majorizes membership in the intersection. Sum over endpoints.
\end{proof}

For instance let $0<\delta'<1$, $A=n^{\delta'}$ and $B'=\ceil{n^{\delta'/4}}$.
If $\log s=n^{o(1)}$ and $\max_j\log L_j\le n^{1-\delta'}$, the positive terms in the logarithm of \eqref{eq:local} are $o(n A^{-1/4})$.
This yields the randomized order of time lower bound for deciding the level set under these local hypotheses.

Global uniqueness of a tuple does not give local multiplicity one.
On $2w$ bits consider the two conditions of weight at least $w$ and weight at most $w$.
A weight-$w$ input has a unique pair of witnesses listing its ones and its zeros.
Yet in any width-$w$ representation of the first condition each nonempty term of positive weight must require at least $w$ ones.
Each weight-$w$ point needs its own terms of total weight at least one, and all are true on the all-ones input.
Thus the local bound is at least $\copyeq{binom(2w,w)}{\binom{2w}w}$.

\subsection{Signs in a sparse formula}

\begin{corollary}\label{cor:sat}
There are fixed patterns of clauses on $\Theta(n)$ variables with $\Theta(n)$ clauses, each involving three distinct variables and each variable occurring at most eight times.
Only $131n$ designated literal signs vary. Each resulting formula has at most one satisfying assignment.
As a function of those signs its satisfiability has linear-size circuits and obeys both bounds of Theorem~\ref{th:main}.
\end{corollary}
\begin{proof}
Use the second family. Introduce a variable for every input and every gate value.
For each gate forbid each inconsistent local assignment by a clause, merging repeated inputs first.
Pin the output to one and each input by a unit clause whose sign specifies its bit (positive for one).
Gate order gives a unique extension precisely on the positive inputs.

Split each variable into its occurrences. For two or more copies impose a directed cycle of implications making them equal.
Each copy occurs in its original clause and at most two implications. For two copies use both opposite implications.
For each missing literal of a short clause introduce a fresh triple of variables and forbid all seven triples other than $000$ by seven clauses.
Use the first variable of this triple positively for the missing literal.
Every auxiliary variable occurs at most eight times, and its value is forced.
The transformation is linear in size, all signs except the designated ones are fixed, and the resulting Boolean function is exactly the circuit output up to the convention for signs.
\end{proof}
These are bounds in the number of variable signs, equivalently within constants in the numbers of variables or clauses. They do not charge a fresh binary encoding of the variable indices at every occurrence.

\section{A second method using only first differences}\label{sec:difference}

A high moment is useful when all short lists of rows can be controlled simultaneously.
We next give an alternative that tests just pairs.
This will yield a simple explicit quartic with a parameter that can be disclosed before computation, and a linear-size cubic on a single block for which every nonzero direction works.

Here $x,y$ have length $n$ each. We also allow the one-block convention $y=x$, meaning that there is only one uniform string and every operation on either block acts on that same string.
Use \eqref{eq:scale} and put
\begin{equation}\label{eq:twopath}
 h=\ceil{n A^{-4\gamma}},\qquad t=\floor{n A^{-9/32}},
 \qquad d=\ceil{t/(16\gamma L)},\qquad h_0=\floor{h/2}.
\end{equation}
In particular $t=o(h/L)$, $d=o(v)$ and $h_0/\sqrt n\to\infty$.
The choice of $t$ gives $n A^{-5/16}=o(t)$ and $t=o(n A^{-1/4}/L)$.
It therefore absorbs the record cost in \eqref{eq:transfer} while leaving enough free positions in both choices of $\gamma$.
For $\varnothing\ne J\subseteq[n]$ of size at most $t$, flip $y$ on $J$.
In the one-block case flip the common string. Denote the resulting sign by $F^J$.
We require that for each $H\subseteq[n]$ with $|H|=h_0$ in the $x$ block, all Fourier coefficients of $F F^J$ in the bits of $H$ have modulus at most $2^{-R_0}$ after every fixing of the other bits.
In the one-block case it suffices to require this when $H\cap J=\varnothing$.

\begin{lemma}[Two copies of the red product]\label{lem:pair}
Assume \eqref{eq:split}, $\deg_y b\le n/128$, and for each red term a set $V_\tau$ of at least $v$ row positions.
After fixing all bits outside any $H\subseteq V_\tau$ of size $h_0$, suppose the Fourier expansion of $r_\tau$ on $H$ has at most $2^e$ nonzero coefficients.
If the above difference condition holds with $R_0\ge2e+2t$, then
\begin{equation}\label{eq:pair}
 \copyeq{abs(E F b R) <= 2^(-t/32)}
 {|\E F b R|\le 2^{-t/32}} .
\end{equation}
Labels are fixed for each term and may differ between terms.
\end{lemma}
\begin{proof}
Choose independent uniform subsets $J_0,D_0$ of $[n]$ of sizes $t,d$ respectively.
For two blocks they refer to $y,x$, respectively. With $\chi_I(y)=(-1)^{\sum_{i\in I}y_i}$ define
\[
 \copyeq{b_(J_0) = sum_(I disjoint J_0) b_hat(I) chi_I(y) binom(n,t)/binom(n-|I|,t), R_(D_0) = sum_(tau with D_0 subset V_tau) binom(n,d) r_tau / binom(|V_tau|,d).}{b_{J_0}=\sum_{I\cap J_0=\varnothing}
       \widehat b(I)\chi_I(y)\frac{\binom nt}{\binom{n-|I|}t},
 \qquad
 R_{D_0}=\sum_{\tau:D_0\subseteq V_\tau}
       \frac{\binom nd}{\binom{|V_\tau|}d}\,r_\tau .}
\]
For two blocks the first expansion holds at fixed $x$, while for one block it is the ordinary Fourier expansion on that block.
The two averages recover $b$ and $R$, and $b_{J_0}$ ignores $y_{J_0}$.
Parseval gives
\[
 \copyeq{E |b_(J_0)|^2 <= (n/(n-n/128-t))^t <= 2^(t/40).}{\E |b_{J_0}|^2\le \left(\frac{n}{n-n/128-t}\right)^t\le 2^{t/40}.}
\]
Indeed each squared coefficient is charged only one power of its reciprocal inclusion probability.

Write $\mathcal D$ for the two subsets and all input bits outside the resampled $y_{J_0}$ positions. In the one-block case the same positions are removed from the common input.
Independence of $J_0,D_0$ at fixed input gives
\[
 \E F bR=\E\big[b_{J_0}\E(FR_{D_0}\mid\mathcal D)\big].
\]
Cauchy--Schwarz bounds its squared modulus by $2^{t/40}\E|\E(FR_{D_0}\mid\mathcal D)|^2$.
In the second moment use two independent choices of $y_{J_0}$, writing $\omega,\omega'$ for the resulting inputs.
They agree elsewhere.
Averaging over $D_0$ gives
\begin{gather}
 \copyeq{|E F b R|^2 <= 2^(t/40) E[F(omega) F(omega') sum_(tau,tau') r_tau(omega) conj(r_(tau')(omega')) W(V_tau,V_(tau'))]}
 {|\E F b R|^2
 \le 2^{t/40}\E\bigg[F(\omega)F(\omega')
       \sum_{\tau,\tau'}r_\tau(\omega)\overline{r_{\tau'}(\omega')}
                W(V_\tau,V_{\tau'})\bigg]},\label{eq:pairCS}\\
 \copyeq{W(V,V') = binom(n,d) binom(|V intersect V'|,d) / (binom(|V|,d) binom(|V'|,d))}
 {W(V,V')=\frac{\binom nd\binom{|V\cap V'|}d}
                  {\binom{|V|}d\binom{|V'|}d}} .\label{eq:overlap}
\end{gather}
The expectation in brackets is real and nonnegative by its derivation.
The falling factorial ratios imply, for large $A$,
\begin{equation}\label{eq:pairW}
 \copyeq{W <= (n/(v-d))^d <= 2^(t/12), |V intersect V'| < h implies W <= (n h/(v-d)^2)^d <= 2^(-t/9)}{W\le\left(\frac{n}{v-d}\right)^d\le2^{t/12},\qquad
 |V\cap V'|<h\ \Longrightarrow\
 W\le\left(\frac{nh}{(v-d)^2}\right)^d\le2^{-t/9}}.
\end{equation}
Indeed the logarithms of the two upper estimates divided by $t$ tend to $1/16$ and $-1/8$.

The diagonal $\omega=\omega'$ has probability $2^{-t}$.
Use \eqref{eq:split} for the diagonal and the small intersections.
For a remaining pair choose $H$ of size $h_0$ in the common intersection, deleting $J_0$ first in the one-block case.
This is possible since $t=o(h)$ and the choice uses only the labels and $J_0$.
Fix both strings on $J_0$ and all other bits except $H$.
The difference set $J$ is fixed and nonempty.
The product of the two red factors has at most $2^{2e}$ Fourier coefficients on $H$.
Each coefficient is bounded by the mean absolute product there.
The difference condition therefore bounds the absolute signed average for this pair by $2^{-2t}$ times its mean absolute product.
After averaging again we can sum these bounds by \eqref{eq:split}, even though $H$ may differ from pair to pair.
This gives
\[
 \copyeq{|E F b R|^2 <= 2^(t/40) (2^(-t+t/12) + 2^(-t/9) + 2^(-2t+t/12)) <= 2^(-t/16).}{|\E F b R|^2\le
    2^{t/40}\big(2^{-t+t/12}+2^{-t/9}+2^{-2t+t/12}\big)
    \le2^{-t/16}.}
\]
In particular the two random subsets in the proof need not be disjoint.
\end{proof}

\subsection{Simultaneous ranks of Hankel submatrices}

For independent fair $Z_1,\ldots,Z_{2n-1}$ let $H[Z]_{ij}=Z_{i+j-1}$.
Ajtai~\cite[Lemmas 4.3--4.9]{Ajtai} and Beame et al.~\cite[Corollary~6.5]{BSSV} use simultaneous submatrix rank bounds with two logarithmic factors in the denominator.
The next argument counts how much rank is gained in a selected block. It saves one of those factors in the range stated.
It concerns the ranks of submatrices without editing entries.
Goldreich and Tal~\cite[Corollaries~1.4 and~3.7]{GT} study the number of changes needed to reduce rank and apply this to a trilinear form.
Up to indexing, their form reappears in \eqref{eq:bilinear}. Here the resources charged are probes and states.

\begin{lemma}\label{lem:hankel}
Let $s_0\le n$, $b=\ceil{1024(1+\log(n/s_0))}$, $s_0\ge2b^2$.
Except with probability at most $2^{-\Omega(s_0)}$, every $s_0$ by $s_0$ submatrix has
\begin{equation}\label{eq:hankel}
 \copyeq{rank H[Z]_(I,J) >= s_0/(128 b)}
 {\rank H[Z]_{I,J}\ge s_0/(128b)} .
\end{equation}
\end{lemma}
\begin{proof}
Group the sorted row and column sets separately into $\copyeq{q = floor(s_0 / b^2)}{q=\floor{s_0/b^2}}$ consecutive blocks of $b^2$ indices, ignoring remainders.
From each matching pair of blocks take $b$ rows and $b$ columns with at least $b^2/2$ distinct sums.
Indeed under independent uniform subset selection, two cells in the same row or column cannot collide, and for a pair with distinct rows and columns the fourth index is fixed by the other three.
The expected number of unordered collisions is at most
$b^2(b-1)^2/(2(b^2-1))<b^2/2$.

Fix the two extracted ordered sets of $qb$ indices, grouped in order into blocks of size $b$.
At a new pair $I,J$ expose all variables with index sum below $\min I+\min J$, using the sum convention $Z_{i+j-1}$.
The previously selected submatrix is known. Choose a full-rank square minor $H_{U,V}$ of that submatrix.
The rank gain is at least the rank of the Schur complement
\[
 D'=H_{I,J}-H_{I,V}H_{U,V}^{-1}H_{U,J}
\]
with zero correction for an empty minor.
For each prescribed matrix the conditional probability that $D'$ equals it is at most $2^{-|I+J|}$.
To see this expose the new sums in increasing order, using one cell $(i,j)$ for each distinct sum.
The correction at that cell uses only smaller sums since all earlier rows and earlier columns have smaller indices.
The prescribed entry thus forces a fresh fair bit.
This reasoning never conditions on the two entire off-diagonal blocks in advance.

By rank factorization at most $2^{b^2/8}$ binary matrices have rank below $b/16$.
The conditional probability of such a small gain is at most $2^{-3b^2/8}$.
All sums used at a stage precede the next minimum.
A union bound over extractions and at least half the stages failing gives at most
\[
 \binom n{qb}^{\!2}2^q 2^{-3qb^2/16}
 \le 2^{2qb\log(2enb/s_0)+q-3qb^2/16}\le 2^{-qb^2/8},
\]
where $\log(2enb/s_0)\le b/64$ and $qb^2\ge s_0/2$.
Outside this event the extracted rank is at least $qb/32\ge s_0/(64b)$.
\end{proof}

\subsection{A quartic with a public block}\label{sec:quartic}

Take independent uniform $x,y\in\F^n$ and $Z\in\F^{3n}$ and put
\begin{equation}\label{eq:quartic}
 \copyeq{g(x,y,Z) = sum_(1<=i<=n, 1<=j<l<=n) y_i x_j x_l Z_(i+j+l-2) (mod 2)}
 {g(x,y,Z)=\sum_{i=1}^n\sum_{1\le j<l\le n}y_i x_j x_l Z_{i+j+l-2}} .
\end{equation}
The entire program can depend on the public parameter $Z$.
For targets with such a parameter, $\cor$ includes the average over $Z$ unless we fix it explicitly. The space and time bounds apply for every $Z$.
We use $\gamma=1/32$ in \eqref{eq:scale} and \eqref{eq:twopath}.

\begin{proposition}\label{prop:quartic}
With probability $1-2^{-\Omega(h)}$ over $Z$, the sign of \eqref{eq:quartic} satisfies the difference condition in Lemma~\ref{lem:pair} with $R_0=c h/L$ for an absolute $c>0$.
Consequently \eqref{eq:actual} holds for $g$ with $Z$ given for free, both averaged over $Z$ and for every such good $Z$.
\end{proposition}
\begin{proof}
For each fixed nonempty $J$ of at most $t$ positions let
$W_a=\sum_{i\in J}Z_{i+a-1}$, $1\le a\le 2n-1$.
As $a$ increases the largest index in the sum gives a fresh independent bit, so $W$ is uniform.
The difference polynomial for the flip of $J$ in $y$ is
$\sum_{j<l}x_jx_l W_{j+l-1}$.

For a quadratic $q$ put $B_q(z,z')=q(z+z')+q(z)+q(z')+q(0)$.
On any $h_0$ free row bits the matrix of this bilinear form contains a submatrix of $H[W]$ on disjoint row and column sets of size $\floor{h_0/2}$.
By Lemma~\ref{lem:hankel}, except with probability $2^{-\Omega(h)}$, its rank is $\Omega(h/L)$ simultaneously for all choices of free coordinates.
The number of possible $J$ is at most $2^{O(t\log(en/t))}=2^{o(h)}$.

Every Fourier coefficient of $(-1)^q$ has modulus at most $2^{-\rank(B_q)/2}$.
Indeed adding a linear term leaves the polar form unchanged, and squaring the sign average and averaging first over the base point leaves only increments in the radical.
This proves the difference condition even with the other row bits fixed arbitrarily.
Use \eqref{eq:transfer} with $\lambda=t/32$ by Lemma~\ref{lem:pair}, since $e=0$ for ordinary paths.
The exceptional mass over $Z$ is smaller than the error in \eqref{eq:actual}.
\end{proof}

\section{Linear-size circuits with large derivative ranks}\label{sec:direction}

We now construct examples for Lemma~\ref{lem:pair} in which both the functions and their first differences use only linear-size circuits.
The one-block version also yields a threshold for the number of free bits needed to keep every first difference nonconstant at fixed algebraic degree.
Braulov et al.~\cite[Theorem~1.1]{Braulov} study directional dispersers of linear circuit size on arbitrary affine spaces of power-law dimension.
Here we fix the degree and restrict to coordinate subcubes, with quantitative rank control for cubics.
Both constructions sample linear forms from an error-correcting code. We use tensor tests to control polarizations.

\begin{theorem}\label{th:polar}
There are nonuniform cubic families of linear circuit size of the following two types.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item\label{it:cross}
For $g(x,y)$ on two $n$-bit blocks and every $u\ne0$, $g(x,y)+g(x,y+u)$ is quadratic in $x$ with polar rank greater than $h'/2$ on every set of $h'\ge16\sqrt n$ row positions.
\item\label{it:same}
For $g(x)$ on $n$ bits and every $u\ne0$, $g(x)+g(x+u)$ has polar rank at least
\begin{equation}\label{eq:polar}
 \copyeq{h' - sqrt(2 n) - C log n if h' <= 32 sqrt(n), h'/2 if h' > 32 sqrt(n)}
 {\begin{cases}
 h'-\sqrt{2n}-C\log n,&h'\le32\sqrt n,\\
 h'/2,&h'>32\sqrt n .
 \end{cases}}
\end{equation}
on every set of $h'$ positions, with an absolute $C$.
\end{enumerate}
In both cases \eqref{eq:actual} holds.
\end{theorem}

\subsection{The two-block construction}

Let $\lambda_a$ denote row $a$ of the code in Lemma~\ref{lem:code}, interpreted as a linear form on $E=\F^n$.
If a tensor of order $d'$ over $E$ is nonzero, contraction against $d'$ independent uniform code rows is nonzero with probability at least $\delta_0^{d'}$.
Fix a nonzero one-dimensional fiber, contract its mode first and use induction on the remaining nonzero tensor.
Consequently $C'n$ independent tuples of rows detect simultaneously any prescribed list of at most $2^{C''n}$ nonzero tensors of fixed order, for a sufficiently large constant $C'$.
This follows by summing the miss probabilities.

Use $C'n$ triples of rows and put
\[
 g(x,y)=\sum_l z_l\lambda_{a_l}(y)\lambda_{b_l}(x)\lambda_{c_l}(x).
\]
First fix the triples, then choose independent fair coefficients $z_l$.
For $H\subseteq[n]$ of size $h'\ge16\sqrt n$, put $l_0=\ceil{16n/h'}$.
Here $E_H$ denotes the coordinate subspace supported on $H$.
Require the triples to detect every nonzero tensor $u\otimes M$ with
\[
 0\ne u\in E,\qquad
 M=\sum_{i=1}^{l_0}(v_i\otimes w_i+w_i\otimes v_i),\qquad v_i,w_i\in E_H .
\]
There are at most $2^{2n+2l_0h'}$ choices at each size, so a single list suffices simultaneously.
For fixed $u,H$ let $B_u$ be the polar form of the difference.
On any $l_0$ independent $v_i\in E_H$, the rows $B_u(v_i,\cdot)$ restricted to $E_H$ have exactly the joint law obtained from a uniform alternating form on $E_H$.
Indeed a linear test $\sum_i B_u(v_i,w_i)$ vanishes identically if $M=0$, and is a fair bit otherwise by detection.
For a uniform alternating form the strict upper triangular part of $M$ is the coefficient vector of the same test. Character averages determine the law.

In dimension $m_0$, if the corresponding row law holds for $l_0$ independent vectors, the probability that a specified such tuple is in the radical is
\[
 2^{-l_0m_0+l_0(l_0+1)/2}.
\]
Change basis and count the independent entries meeting the first $l_0$ rows.
The expected number of ordered independent radical tuples is at most $2^{l_0(l_0+1)/2}$.
A radical of dimension at least $b\ge l_0+1$ contains
$\prod_{i=0}^{l_0-1}(2^b-2^i)\ge 2^{l_0 b-1}$ such tuples by bounding the sum of the missing fractions.
For $m_0=h'$ and $b=\ceil{h'/2}$ the probability of rank at most $h'/2$ is therefore at most
\[
 2^{1-l_0(h'-l_0-1)/2}\le2^{-6n}
\]
for large $n$. Indeed $l_0 h'\ge16n$ and $(l_0+1)/h'\le1/16+o(1)$.
Sum over at most $2^{2n}$ choices of $u,H$ to fix the coefficients.

\subsection{A single input block}

Use instead
\begin{equation}\label{eq:diag}
 g_d(x)=\sum_{l=1}^{C_dn} z_l\prod_{i=1}^d\lambda_{a_{li}}(x),
 \qquad d\ge3\ \text{fixed}.
\end{equation}
The $d$-fold difference of a product of $d$ linear forms is the determinant of the matrix of the forms on the increments.
Indeed the terms surviving all differences assign one distinct increment to each factor, and signs agree in characteristic two.
We identify an exterior product of basis vectors with the sum of its distinct permutations in the tensor power.
This linear map is injective even over $\F$, since different exterior basis elements have disjoint tensor supports.

First take $d=3$. Given $u,H$, let $E'$ equal $E_H$ if $u\notin E_H$ and otherwise choose a complement of $\langle u\rangle$ in $E_H$.
With $m_0=\dim E'$, multiplication by $u$ in the exterior algebra is injective on $\bigwedge^2 E'$.
The tensor tests for the polar form on $E'$ are $u\wedge A$.
For $h'\le32\sqrt n$ include all nonzero $A\in\bigwedge^2 E'$ in the detection list.
For $h'>32\sqrt n$ include all nonzero $A=\sum_{i=1}^{l_0}v_i\wedge w_i$ with $v_i,w_i\in E'$ and $l_0=\ceil{16n/m_0}$.
The list over all $u,H$ has size $2^{O(n)}$, since $\copyeq{binom(m_0,2) <= 512 n}{\binom{m_0}2\le512n}$ in the first case and $2l_0m_0=O(n)$ in the second.
Fix detecting triples and randomize $z$.
As before these tests give respectively a uniform alternating form and the indicated uniform row law.

For the large sets a rank below $h'/2$ gives radical dimension at least $m_0/2-1$ on $E'$.
The tuple bound gives failure probability at most
$2^{1+l_0(l_0+1)/2-l_0(m_0/2-1)}\le2^{-6n}$ for large $n$.
For the small sets, the probability that a fixed $b$-space is in the radical equals $2^{-bm_0+b(b+1)/2}$.
The number of such spaces is at most $4\cdot 2^{b(m_0-b)}$ by counting ordered bases and using
$\prod_{i\ge1}(1-2^{-i})\ge1/4$.
The chance of nullity at least $b$ is therefore at most $4\cdot2^{-b(b-1)/2}$, also valid when $b>m_0$.
Set $b=\ceil{\sqrt{2n}+100\log n}$.
Summing over at most $\copyeq{2^n sum_(i<=32 sqrt(n)) binom(n,i)}{2^n\sum_{i\le32\sqrt n}\binom ni}$ small-set choices gives $o(1)$.
Restriction to $E'$ discards at most one dimension, which proves \eqref{eq:polar} for a suitable fixed choice.

All these circuits reuse the same code and take linear size.
For either family take $\gamma=1/16$ in \eqref{eq:twopath}. Since $h_0>32\sqrt n$ eventually, every Fourier coefficient of the difference sign on $h_0$ coordinates has modulus at most $2^{-h_0/4}$.
Use Lemma~\ref{lem:pair} and \eqref{eq:transfer}, with $\lambda=t/32$, to finish the proof of Theorem~\ref{th:polar}.

The local multiplicity argument of Proposition~\ref{prop:local} also applies to these cubics and to the quartic for each good public block.
In \eqref{eq:local} replace $nA^{-1/4}$ in the exponent by $t$ from \eqref{eq:twopath}.
Indeed the same coloring retains a fraction at least $p^k/4$, the blue degree is at most $n/128$ for large $A$, and each retained red product is constant on its omitted coordinates after fixing the rest.
Apply Lemma~\ref{lem:pair} with $e=0$ and absorb $4p^{-k}$ since $\log A=o(t)$.

\subsection{How many free bits are necessary?}

The same construction gives a degree-dependent limitation of the difference method.
A coordinate subcube of dimension $h'$ fixes all but $h'$ positions. We allow the direction of the difference to lie inside or outside the free coordinate space.

\begin{proposition}\label{prop:threshold}
For fixed $d\ge3$ let $h_d(n)$ be the least $h'$ for which a Boolean function of degree at most $d$ has every nonzero directional difference nonconstant on every $h'$-dimensional coordinate subcube.
Set $h_d(n)=+\infty$ if no such function exists. For $j=d-1$ let $s_j$ be the smallest integer $s$ with $\copyeq{sum_(i=1)^j binom(s,i) >= n}{\sum_{i=1}^j\binom{s}{i}\ge n}$.
For all sufficiently large $n$,
\begin{equation}\label{eq:threshold}
 \copyeq{0 <= h_d(n) - s_j <= C log n for d = 3, and 0 <= h_d(n) - s_j <= 2 for d >= 4}
 {0\le h_d(n)-s_j\le
 \begin{cases}
 C\log n,&d=3,\\
 2,&d\ge4 .
 \end{cases}}
\end{equation}
Here $s_j=(j!\,n)^{1/j}+O_d(1)$ by expanding the binomial coefficients.
The construction for the upper bound uses a linear-size circuit, and on each subcube of the dimension used in that construction each nonzero directional difference has degree exactly $j$.
For $d=3$ the circuit may also satisfy \eqref{eq:polar}.
\end{proposition}
\begin{proof}
Fix $H$ of size $h'$ and let $f$ be a function with the required property.
For every $x\in\F^n$ record the coefficients of degrees one through $j$ in the function $\copyeq{p |-> f(x+p)}{p\mapsto f(x+p)}$ on $E_H$.
Its degree-$d$ coefficients are independent of $x$: only monomials of degree $d$ supported in $H$ can contribute.
If distinct $x,x'$ gave the same record, the difference in direction $x+x'$ would be constant on $x+E_H$.
Thus all $2^n$ records are distinct, including those from different translations within the same subcube. This gives
\[
 \copyeq{n <= sum_(i=1)^j binom(h',i)}{n\le\sum_{i=1}^j\binom{h'}{i}} .
\]

For the upper bound take $h'=s_j+\ceil{C\log n}$ for $j=2$ and $h'=s_j+2$ for $j\ge3$.
In \eqref{eq:diag} require detection of every nonzero tensor $u\wedge A$ for $|H|=h'$ and $A\in\bigwedge^j E_H$.
There are at most $\copyeq{2^(2n+binom(h',j)) = 2^(O_d(n))}{2^{2n+\binom{h'}j}=2^{O_d(n)}}$ tests.
For fixed $u\ne0,H$, the vector of degree-$j$ coefficients of the difference is linear in $z$ and independent of the exterior.
Its annihilating tests are exactly those with $u\wedge A=0$, by detection and the determinant formula.
Hence its rank is $\dim(u\wedge\bigwedge^j E_H)$.
For $u\notin E_H$ exterior multiplication is injective on $\bigwedge^j E_H$.
For $u\in E_H$ use a basis starting with $u$ and count the basis wedges omitting $u$.
The two ranks are $\copyeq{binom(h',j)}{\binom{h'}j}$ and $\copyeq{binom(h'-1,j)}{\binom{h'-1}j}$, respectively.
For uniform $z$ the probability that the vector vanishes is $2^{-r'}$ if the rank is $r'$.
Only $2^{h'}-1$ directions can have the smaller rank for each $H$, so the total failure probability is at most
\[
 \copyeq{binom(n,h') (2^(n-binom(h',j)) + 2^(h'-binom(h'-1,j)))}
 {\binom n{h'}\left(2^{n-\binom{h'}j}+2^{h'-\binom{h'-1}j}\right)} .
\]
The second term tends to zero since $\copyeq{binom(h'-1,j) ~ n}{\binom{h'-1}j\sim n}$ and $h'\log(en/h')=o(n)$.
For $j=2$ the first tends to zero for large enough $C$ since $\copyeq{binom(h',2) - n >= (h' - s_j - 1) s_j}{\binom{h'}2-n\ge (h'-s_j-1)s_j}$.
For $j\ge3$, putting $s=s_j$ and expanding twice by Pascal's rule gives
\[
 \copyeq{binom(s+2,j) - n >= binom(s,j-1) - sum_(i=1)^(j-3) binom(s,i)}
 {\binom{s+2}j-n\ge\binom{s}{j-1}-\sum_{i=1}^{j-3}\binom{s}{i}} .
\]
The right side has order $s^{j-1}$ and dominates $h'\log(en/h')$. This proves the upper bound.
For cubics include both lists of tensor tests and sum the three failure bounds before fixing $z$.
\end{proof}

\section{Queries with quantum access}\label{sec:quantum}

There are two different ways to limit the reach of a quantum query.
One can restrict which bits are available in superposition, or describe the actual dependence of each interval map on the input.
We give statements of both kinds.
The polynomial representation follows the query method of Beals et al.~\cite{Beals}.
For other restrictions on the width of quantum branching programs see Bera and SAPV~\cite{Bera}. Here $S$ measures the logarithm of the dimension of all information transmitted across each boundary, including classical control.

\subsection{Instruments at the interval boundaries}

Within each interval the probe bounds hold for every branch of the prescribed sequence of operations. Consider a finite instrument in interval $j$ with record $\tau$ and Kraus matrices $K_{\tau,l}$, with the interval index suppressed.
On every input $\sum_{\tau,l}K_{\tau,l}^*K_{\tau,l}=I$.
The input to the first interval is a fixed state. The final output is obtained by a fixed two-outcome measurement.
Records may be correlated with later actions only through the transmitted state.
The state dimension at each cut is at most $2^S$.
In particular the record in the following argument need not be available to the next interval.
For a pair of input indices $a,b$ and output indices $c,d$ the coefficient on a matrix unit is
\[
 \copyeq{a_tau = sum_l (K_(tau,l))_ca conjugate((K_(tau,l))_db), sum_tau |a_tau| <= ((sum_(tau,l) |(K_(tau,l))_ca|^2)(sum_(tau,l) |(K_(tau,l))_db|^2))^(1/2) <= 1}{
 a_\tau=\sum_l (K_{\tau,l})_{ca}\overline{(K_{\tau,l})_{db}},\qquad
 \sum_\tau |a_\tau|\le
 \Biggl(\sum_{\tau,l}|(K_{\tau,l})_{ca}|^2
       \sum_{\tau,l}|(K_{\tau,l})_{db}|^2\Biggr)^{1/2}\le1 .}
\]
The same estimate applies at the first and last intervals by absorbing a decomposition of the initial state and a measurement factor of the last effect, respectively.
More explicitly, at the start write the state as $\sum_i p_i u_i u_i^*$ and use the columns $\sqrt{p_i}K_{\tau,l}u_i$.
At the end replace $K_{\tau,l}$ by $E_o^{1/2}K_{\tau,l}$ and sum the diagonal entries for output $o$ of effect $E_o$.
Thus one may take the first input and last output one-dimensional, with $o$ fixed in the boundary index.
Expanding only the intervening density matrices yields \eqref{eq:products} with at most $2^{1+2(B-1)S}$ choices.
The complete records themselves have nonnegative joint probabilities.

Each bit oracle acts by adding the addressed bit modulo two to an answer bit, or by the corresponding phase.
Its entries are affine in the bits. Products with fixed operations and sums over internal indices give degree at most $w_j$ in each amplitude and $2w_j$ in each interval coefficient.
For a classical address one can record the address and the measured answer. A record with adaptive classical addresses fixes them, including on inputs on which its coefficient vanishes.
The same polynomial bound applies after summing over any fixed family of records.
These claims use query bounds on the specified operations, with no free input dependence in intermediate maps.

\begin{theorem}[One coherent block]\label{th:coherent}
Take \eqref{eq:scale}, $\copyeq{T <= k n}{T\le kn}$, with nearly equal interval budgets.
Allow arbitrary coherent queries on $y$ and adaptive classical probes on $x$.
In addition, allow up to $q_j$ queries in interval $j$ that can coherently access $x$, counted in the total budget. Such a query is charged whenever its allowed address space includes row positions, regardless of its amplitude on them.
Then \eqref{eq:actual} holds in each of the following cases.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For the two families in Theorem~\ref{th:main}, $\copyeq{sum_j q_j <= floor(n A^(-1/4)) / 512}{\sum_j q_j\le\floor{n A^{-1/4}}/512}$.
\item For the quartic \eqref{eq:quartic} with $Z$ public, $\copyeq{sum_j q_j <= h / L^3}{\sum_j q_j\le h/L^3}$ with $\copyeq{gamma = 1/32}{\gamma=1/32}$.
\item For the two-block cubic in Theorem~\ref{th:polar}, $\copyeq{sum_j q_j <= h / 512}{\sum_j q_j\le h/512}$ with the same choice of $\gamma$.
\end{enumerate}
\end{theorem}
\begin{proof}
Label each record with the set of classical row addresses in its interval.
Lemma~\ref{lem:choice} applies. For $\ell=\floor{L/4}$ and $C_0>16/\delta$, the blue product has column degree at most $2b_0<\delta m/(2r)$ in the first case.
The red term on $V_C$ has degree at most $2\sum_jq_j\le u/256$.
Use Lemma~\ref{lem:moment}.

In the last two cases $2b_0\le n/128$ for large $A$.
For the quartic, on any $h_0$ untouched positions each red term has degree at most $2h/L^3$, hence the logarithm of its Fourier support size is
\[
 \log\sum_{i\le 2h/L^3}\binom{h_0}i=O(h\log L/L^3)=o(h/L).
\]
This is enough in Lemma~\ref{lem:pair} since $R_0=\Omega(h/L)$ and $t=o(h/L)$.
For the cubic the corresponding degree is at most $h/256$.
The logarithm of the support size is bounded by
$h_0(H_2(1/128)+o(1))< h_0/10$, while $R_0=h_0/4$ suffices.
Thus $R_0\ge 2e+2t$ also in this case.
Apply \eqref{eq:transfer} to conclude.
\end{proof}

The third assertion also applies to the cubic on a single block of even length $2n$ split in any fixed way into two equal halves.
Use the chosen halves for the classical and coherent blocks. The rank bound applies to all sets of $h_0$ positions in the first half because $h_0/\sqrt{2n}\to\infty$.
Here the scales in \eqref{eq:scale} and \eqref{eq:twopath} use the half-length $n$.

The budgets admit a version for classical records of variable length.
Let $Q_*$ be the integer part of the corresponding upper bound on $\sum_j q_j$ in the theorem.
Suppose that the operations selected by each local classical record specify the number $e_{j,\tau_j}$ of queries with coherent row access in that interval.
Write $Q_{\rm row}=\sum_j e_{j,\tau_j}$ for the random total under the actual joint law.
Then in each of the three cases,
\begin{equation}\label{eq:variable}
 \copyeq{abs(correlation) <= Pr(Q_row > Q_*) + exp(-c n A^(-1/2))}
 {|\text{correlation}|\le\Pr[Q_{\rm row}>Q_*]+\exp(-c n A^{-1/2})}.
\end{equation}
Indeed take these integers as the extra labels in \eqref{eq:good} with $e=Q_*$.
They are bounded by $\ceil{kn/B}\le n$ for large $A$.
Lemma~\ref{lem:choice} puts every record with $Q_{\rm row}\le Q_*$ in $\mathcal G$.
After sampling, each retained red tuple has total coherent row cost at most $Q_*$. The preceding degree bounds apply to each such tuple, since its classical records fix the query types and classical addresses.
Equation~\eqref{eq:transfer} proves \eqref{eq:variable}.
Crucially the retained sum is restricted by the \emph{red} cost once the reports are fixed. Restricting by a joint cost after splitting the product could couple the factors.

For $P=n/(S+1)\to\infty$ and $T=o(n\log P/\log\log P)$, suppose the absolute correlation is at least a constant $\eta>0$.
For every fixed $\zeta>0$ the probability of using at least $nP^{-\zeta}$ coherent row queries is then at least $\eta-o(1)$.
Indeed choose $A=P^\eps$ with $0<\eps<\min(1,4\zeta)$, so each $Q_*$ eventually exceeds $nP^{-\zeta}$.
This assertion requires query types determined by classical records. It does not assign a trajectory to a superposition of addresses, and leaves the fully coherent time complexity open.

\subsection{A necessary condition on arbitrary records}

Take the one-block function from Theorem~\ref{th:polar} and $\gamma=1/16$.
For every interval record prescribe $I_{j,\tau}\subseteq[n]$ and an integer $0\le e_{j,\tau}\le n$.
Use the effective interval coefficients of \eqref{eq:products}, with the initial state and final measurement already absorbed as above.
For every such boundary matrix entry of the record require
\begin{equation}\label{eq:support}
 \left|\{J\setminus I_{j,\tau}:\widehat a_\tau(J)\ne0\}\right|
 \le 2^{e_{j,\tau}} .
\end{equation}
The set of frequencies may depend on the entry, but the labels $I_{j,\tau},e_{j,\tau}$ must be common to all entries for that record. One fixed parity off $I_{j,\tau}$ is allowed even at $e_{j,\tau}=0$.

\begin{proposition}\label{prop:dependency}
Let $\mathcal G$ be \eqref{eq:good} with blue budget $n/256$ and red budget $\floor{h/128}$.
For any instruments as above with interval degrees at most $2w_j$ on the single input block,
\begin{equation}\label{eq:instruments}
 \copyeq{abs(E (-1)^(g(x)+output)) <= Pr(G fails) + exp(-c n A^(-1/2))}
 {\left|\E(-1)^{g(x)+\mathrm{output}}\right|
 \le\Pr(\mathcal G^c)+\exp(-\Omega(n A^{-1/2}))} .
\end{equation}
Here we keep $B,A,S$ from \eqref{eq:scale} and allow arbitrary interval budgets.
\end{proposition}
\begin{proof}
The sampling and transfer argument uses the two budget tests only as functions of the revealed records. It therefore works with the indicated replacement and arbitrary $w_j$.
On a common omitted set $H$ of size $h_0$, restricting the other coordinates cannot increase the number of projected frequencies in \eqref{eq:support}.
The support sizes multiply as upper bounds under products, since the frequencies combine by symmetric difference.
Thus $e=\floor{h/128}$ works in Lemma~\ref{lem:pair}, where $R_0=h_0/4$ suffices.
The blue degree is at most $n/128$, and the transfer follows.
\end{proof}

For example suppose $w_j\le\ceil{Kn/B}$, $1\le K\le A^{1/16}$.
Set $b=\floor{B/(512K)}$ and let $d_i$ count the intervals whose record label contains $i$.
On $\mathcal G^c$ with total label cost at most $h/128$,
\[
 \copyeq{sum_i binom(b,d_i) / binom(B,d_i) < 2v, number of i with d_i <= r is < 2v (2048 K)^r for 0 <= r <= b/2.}{\sum_i\frac{\binom b{d_i}}{\binom B{d_i}}<2v,\qquad
 |\{i:d_i\le r\}|<2v(2048K)^r\quad(0\le r\le b/2).}
\]
Indeed any $b$ blue intervals are within budget. The sum is the expected number of untouched coordinates for a uniform such choice, and each ratio with $d_i\le r$ is at least $(2048K)^{-r}$.
When $K\le L^{C}$ for a fixed $C$, take $r=\floor{L/(32\log(2048K))}$.
If the absolute correlation is at least $\eta>0$, with probability at least $\eta-\exp(-\Omega(n A^{-1/2}))$ either the total label cost exceeds $h/128$ or all but fewer than $2n A^{-1/32}$ positions appear in more than $r$ interval labels.
This is a condition on how a measurement record can localize dependence.
The choice $I_{j,\tau}=[n]$ is always possible and makes the condition uninformative for unrestricted access.

\section{When read counts can be predicted}\label{sec:counts}

The preceding randomized bounds do not assume that the visited addresses are predictable.
For a related function, predicting only the \emph{total counts}, with no information on their order, leads to a full logarithmic factor.
We give a quantitative statement allowing partial prediction, common advice and the actual states at the interval boundaries.

Let $x,y$ be independent uniform $n$-bit strings and $Z$ an independent uniform $(2n-1)$-bit string available for free.
The target is
\begin{equation}\label{eq:bilinear}
 \copyeq{g_0(x,y,Z) = x^T H[Z] y (mod 2)}
 {g_0(x,y,Z)=x^{\mathsf T}H[Z]y}.
\end{equation}
Let $c_x,c_y$ be the vectors of total probe counts at each position in the respective blocks in a classical randomized program.
Fix $0<a<1/8$ and take
\begin{equation}\label{eq:predict}
 \begin{gathered}
 \copyeq{P = n / (S+1) tends to infinity, T <= a n log P, B = ceil(P^(3a))}
 {P=n/(S+1)\to\infty,\qquad T\le a n\log P,\qquad B=\ceil{P^{3a}}},\\
 \copyeq{theta = P^(-1+5a), h = floor(n theta P^(-a) / 4), b = ceil(1024(1 + log(n/h)))}
 {\theta=P^{-1+5a},\quad h=\floor{n\theta P^{-a}/4},\quad
 b=\ceil{1024(1+\log(n/h))}},\\
 \copyeq{R_0 = floor(h/(128 b)), m_0 = floor(R_0/16), w = floor(R_0/(32 log P))}
 {R_0=\floor{h/(128b)},\quad m_0=\floor{R_0/16},\quad
 w=\floor{R_0/(32\log P)}} .
 \end{gathered}
\end{equation}
Here $R_0$ is a rank guarantee. We reserve $m_0$ bits for advice and allow $w$ errors per erased block.
Independently erase each position in either block with probability $\theta$, independently of the computation. Write $D_x,D_y$ for the two erasure sets.
One predictor sees $D_x,x_{[n]\setminus D_x},y$ and predicts $c_y$.
The other sees $D_y,y_{[n]\setminus D_y},x$ and predicts $c_x$.
Both know $Z$, the program coins and the actual intermediate states separating $B$ intervals of lengths differing by at most one. They also receive the same $m_0$ advice bits, chosen using the whole input, $Z$ and the coins before the erasures. Shorter strings use a fixed padding convention.
Neither predictor sees the erasure set of the other.
Additional predictor randomness is independent of the input, program coins and erasures.
Neither the advice nor the intermediate states are charged as extra probes by the predictors, which may use unrestricted computation.

\begin{theorem}[Prediction of counts]\label{th:predict}
Let $\Delta_x,\Delta_y$ count the positions with incorrect predictions of $c_x,c_y$, respectively.
In the setting of \eqref{eq:predict},
\begin{equation}\label{eq:predmain}
 \copyeq{abs(cor(g_0,B)) <= Pr(Delta_x + Delta_y > w/(4 theta)) + o(1)}
 {|\cor(g_0,\bp)|\le
       \Pr[\Delta_x+\Delta_y>w/(4\theta)]+o(1)} .
\end{equation}
The error term is uniform over the program and predictors for fixed $a$.
\end{theorem}

\begin{proof}
Color the $B$ intervals independently blue or red with equal probabilities, independently of all other randomness.
For the actual path let $U$ be the positions of $D_x$ untouched by blue and $V$ those of $D_y$ untouched by red.
Before erasing, the expected number of $x$ positions untouched by blue is at least $n2^{-T/n}\ge nP^{-a}$ by convexity, using each position's number of visiting intervals.
Changing one color affects at most $\ceil{T/B}$ positions, so the variance is at most $B\ceil{T/B}^2$ by exposing colors in order and summing conditional squared increments.
Its ratio to $(nP^{-a})^2$ is $O(P^{-a}\log^2 P)=o(1)$.
With probability $1-o(1)$ at least $nP^{-a}/2$ positions remain. The erasure set picks at least $h$ of them with probability $1-o(1)$ by a binomial tail bound, since $h\ge n^{4a}/5$ for large $n$.
The same holds for $V$.

Call a point accurate if at most $w$ mistakes about $c_y$ occur in $D_y$ and at most $w$ mistakes about $c_x$ in $D_x$.
Given the input, all coins and $D_x$, the former error locations before intersection with $D_y$ are independent of $D_y$.
If $\Delta_y\le w/(4\theta)$ the conditional mean inside $D_y$ is at most $w/4$.
By a binomial tail estimate the probability of exceeding $w$ while having this small $\Delta_y$ is at most $(e/4)^w=o(1)$, since $w=\Theta(h/(\log P)^2)\to\infty$.
Apply the same argument in reverse.
The total probability of inaccuracy is at most the probability in \eqref{eq:predmain} plus $o(1)$.

Fix $Z$, the coins, colors and erasure sets.
Write $q$ for the $B-1$ intermediate states together with the output bit.
Partition inputs by $q$, by $U,V$ and by all bits outside $U,V$.
Each nonempty class is a product $\mathcal R\times\mathcal C$ in $x_U,y_V$.
Indeed the red intervals started at the specified states must avoid $V$, hit every position of $D_y\setminus V$ collectively and give the prescribed endpoints or final output.
Rejecting at the first attempted visit to $V$ makes these tests functions only of $x_U$ after the exterior is fixed.
Blue gives the other factor.
Neither advice nor prediction accuracy is part of this partition.

For each candidate $q$, simulate only blue from the specified starts, ignoring failed endpoint tests. In this simulation use $U$ for the positions of $D_x$ untouched by blue, whether or not $q$ is the actual record.
Erase $x_U$ and retain all other bits, including the entire string $y$.
These partial strings partition the input cube into subcubes, since every completion has the same blue paths.
Within one such subcube, the predicted $c_y$ is determined once the advice is supplied.
The blue probe counts $b_j^y$ are fixed, and on an input with actual record $q$,
\[
 V=\{j\in D_y:c_y(j)=b_j^y\}.
\]
Indeed equality of the counts says exactly that red never visits $j$.
For an accurate point, the advice determines the predicted membership vector of $V$, and specifying at most $w$ coordinates to toggle gives $V$ itself.
This determines its class, since $q,U,x_{[n]\setminus U}$ and $y$ are fixed in this simulation.
Consequently at most
\[
 \copyeq{M = 2^(m_0) sum_(i=0)^w binom(n,i)}
 {M=2^{m_0}\sum_{i=0}^w\binom ni}
\]
classes with record $q$ have an accurate point \emph{in this subcube}.
Since $\log(en/w)=(1-4a)\log P+2\log\log P+O(1)\le 2\log P$ eventually,
\[
 \copyeq{log M <= m_0 + w log(e n/w) <= R_0/8}
 {\log M\le m_0+w\log(en/w)\le R_0/8}.
\]
Write $\alpha=|\mathcal R|/2^{|U|}$ and $\beta'=|\mathcal C|/2^{|V|}$.

Let $\mathcal A$ be the event of accuracy.
In a single subcube a class with record $q$ occupies at most the fraction $\alpha$, since only $x_U$ varies.
For $0<\lambda<1$, accurate inputs with this record and $\alpha<\lambda$ thus occupy at most the fraction $M\lambda$.
Sum with the subcube probabilities for this $q$ and then over records. Reversing colors and blocks gives the column estimate, so
\begin{equation}\label{eq:accuratemass}
 \copyeq{Pr(accurate and min(alpha,beta') < lambda) <= 2 * 2^(1+(B-1)S) M lambda}
 {\Pr[\mathcal A,\ \min(\alpha,\beta')<\lambda]
 \le 2\cdot 2^{1+(B-1)S}M\lambda} .
\end{equation}
This counts only accurate inputs. A class can meet a second subcube with no accurate point there.

With $b,R_0$ as in \eqref{eq:predict} we have $h\ge2b^2$ eventually.
Thus Lemma~\ref{lem:hankel} gives rank at least $R_0$ for every submatrix with at least $h$ rows and columns, except on an event $\mathcal E$ of probability $o(1)$ over $Z$.
We have $R_0=\Theta(h/\log P)$ and $BS=O(nP^{-1+3a})=o(R_0)$, since $P^{-a}\log P\to0$.

Take $\lambda=2^{-R_0/4}$. Discard whole classes if $\mathcal E$ occurs, if either free set has size below $h$, or if either density is below $\lambda$.
By \eqref{eq:accuratemass} their total probability is at most
\[
 \Pr[\mathcal A^c]+\Pr[\mathcal E\cup\{\min(|U|,|V|)<h\}]
       +2\cdot 2^{1+(B-1)S}M\lambda
 =\Pr[\mathcal A^c]+o(1).
\]
Indeed the exponent in the last term is at most $2+BS-R_0/8\to-\infty$. Inaccuracy is charged once, outside the sum over records.

On each remaining rectangle, up to separate row and column signs, the target is a bilinear sign of rank at least $R_0$.
Its operator norm for the two uniform probability measures on the free cubes is at most $2^{-R_0/2}$.
Indeed the product with its adjoint has kernel given by equality of row characters, each equivalence class having uniform mass at most $2^{-R_0}$.
Applying the operator bound to the two indicators and dividing by $\alpha\beta'$ gives an absolute average at most
$2^{-R_0/2}/\sqrt{\alpha\beta'}\le2^{-R_0/4}$.
The output is constant on that entire rectangle, and no conditioning on accuracy is used there.
Averaging and using the bound on $\Pr[\mathcal A^c]$ proves \eqref{eq:predmain}.
The proof bounds the modulus of the input average for each fixed $Z$ and choice of coins before averaging these bounds. Hence the same right side controls the mean of those moduli.
\end{proof}

\begin{example}\label{ex:slices}
Take four bits per block, erase both blocks and use one red interval with constant output.
Read $x_1,x_2$ and then $y_i$ for $i=1+2x_1+x_2$.
The predictor seeing $y$ guesses the queried index as
$1+2(y_1\oplus y_3)+(y_2\oplus y_4)$, and the other predictor knows the $x$ counts exactly.
Use no advice and allow no mistakes. For each fixed $y$ only one value of $i$ gives accuracy, a fraction $1/4$ of the slice.
Yet each of the eight classes indexed by $(i,y_i)$ contains an accurate point, because fixing one bit of $y$ leaves both parities jointly free.
Their union has mass one. This illustrates why accuracy in \eqref{eq:accuratemass} is tested on the input itself.
\end{example}

\begin{corollary}\label{cor:count}
For the bilinear target \eqref{eq:bilinear}, if the counts in each block depend only on that block, the public parameter and the coins, constant advantage requires $\Omega(n\log P)$ probes, regardless of the order.
More generally, in \eqref{eq:predict} constant absolute correlation forces mean certificate length
\begin{equation}\label{eq:cert}
 \copyeq{mean certificate length >= c P^(1-6a) / (log P)^2}
 {\Omega\big(P^{1-6a}/(\log P)^2\big)}
\end{equation}
for determining individual counts by bits of the other block, even with the stated common information.
For $g$ any count, define $\mathcal I_x(g)=\sum_{i=1}^n\Pr[g(x,y)\ne g(x+e_i,y)]$, keeping the coins and $Z$ the same, and define $\mathcal I_y$ symmetrically. Then
\begin{equation}\label{eq:influence}
 \copyeq{sum_j I_x(c_y(j)) + sum_i I_y(c_x(i)) >= c n P^(1-6a)/(log P)^2}
 {\sum_j\mathcal I_x(c_y(j))+\sum_i\mathcal I_y(c_x(i))
       =\Omega\big(n P^{1-6a}/(\log P)^2\big)} .
\end{equation}
\end{corollary}
\begin{proof}
For a given input and count, a certificate fixes enough opposite-block bits that every completion consistent with the known information gives that count.
Here the known information comprises the count's own block, $Z$, the program coins, the intermediate states and the $m_0$ advice bits. The program itself has no advice.
Take a shortest such certificate before erasures.
If none of its bits is erased, searching all consistent completions recovers the value.
Averaging over all $2n$ counts and inputs with mean certificate length $d$, the expected number of errors is at most $2n\theta d$.
By \eqref{eq:predmain} it is at least a constant times $w/\theta$.
Hence $d=\Omega(w/(n\theta^2))$. Substituting $w=\Theta(n\theta P^{-a}/(\log P)^2)$ gives \eqref{eq:cert}.
Zero errors prove the first assertion.
For the last, ignore advice and refill the erasures by independent fair bits.
Resampling one coordinate changes a count with probability half its flip probability, and intermediate strings remain uniform.
The expected total errors are therefore at most $\theta/2$ times the left side of \eqref{eq:influence}.
\end{proof}
In particular, for $S=n^{o(1)}$ and $T=o(n\log n)$, constant correlation forces the sum of influences to be $n^{2-o(1)}$.
Indeed $a$ can be taken arbitrarily small and the sum is at most $2n^2$.

\section{Information at a circuit separator}\label{sec:sep}

Why can a linear-size circuit succeed where a linear-time program fails?
The circuit in Section~\ref{sec:linear} retains values on many wires.
We show that, in \emph{every} linear-size circuit for that family, one cannot break the gate graph into small pieces by guessing a collection of gate values from local data with substantial probability.
The proof uses the same row products as the program bounds. The obstacle here is that a wire crossing a cut need not point in the direction in which we would like to evaluate the circuit.

G\'al and Jang~\cite{GJ} derive depth simulations from small separators or segregators.
Our question concerns the joint distribution of values at deleted gates.
In the undirected graph used here the vertices are the gates only. An edge represents a wire from one gate to another.
Input bits are available wherever a wire from the input is used.

\subsection{Forbidding pairs of local events}

\begin{lemma}\label{lem:orientation}
Let $A,B,C$ be finite random variables. Suppose $m_0$ pairs of predicates satisfy
$F_i(A,C)G_i(B,C)=0$ almost surely.
There are random bits $O_i$ such that $O_i=0$ forces $F_i=0$, $O_i=1$ forces $G_i=0$, and
\begin{equation}\label{eq:orientation}
 \copyeq{I(A,B : O given C) <= 2 sqrt(m_0 (ln 2) I(A : B given C))}
 {I((A,B);O\mid C)\le2\sqrt{m_0(\ln2)I(A;B\mid C)}}.
\end{equation}
The coefficient $2$ is best possible.
\end{lemma}
\begin{proof}
Condition on $C$ and the bits chosen so far. Write $F,G$ for the next pair and $p,q$ for their probabilities of being one.
Take $O_i=1$ on $F=1$, and $O_i=0$ on $G=1$.
When both are zero, take $O_i=1$ with probability $p/(p+q)$ using fresh randomness, with a constant choice if $p+q=0$.
In the current conditional law
\[
 I((A,B);O_i)=I((F,G);O_i)=(p+q)H_2(p/(p+q))\le2\sqrt{pq}
\]
when $p+q>0$. To see the entropy bound, the difference
$\sqrt{1-t^2}-H_2((1-t)/2)$ vanishes at $0$ and $1$.
Its derivative for $t=\tanh z$, $z>0$, has the sign of $z/\sinh z-\ln 2$, which changes once from positive to negative.

Knowing $O_i$ fixes at least one predicate. Thus the chain rule and data processing give
\begin{align*}
 I(A;B)-I(A;B\mid O_i)
 &=I(A;O_i)+I(B;O_i)-I((A,B);O_i)\\
 &\ge I(F;G)-I(F;G\mid O_i)=I(F;G)\ge pq/\ln2 .
\end{align*}
The last inequality follows by comparing the joint law with the product law on the event $FG=0$, of product probability $1-pq$.
Average over the conditioning, sum the drops and apply Cauchy--Schwarz. This proves \eqref{eq:orientation}.
For sharpness take one pair $(A,B)=(F,G)$ with probabilities $p,p,1-2p$ at $(1,0),(0,1),(0,0)$.
Conditional on exactly one entry being one, a valid bit reveals which entry, so it costs at least $2p$ bits on average by the chain rule.
Here $I(A;B)=(p^2+O(p^3))/\ln2$ as $p\downarrow0$.
\end{proof}

For a related counting example take two disjoint $a$-subsets of $[m_0]$ and use the membership predicates.
A fixed orientation permits $\copyeq{binom(s,a) binom(m_0-s,a)}{\binom{s}{a}\binom{m_0-s}{a}}$ pairs when $s$ coordinates are assigned to the first set.
This is maximized at $s=\floor{m_0/2}$ by taking ratios of adjacent terms.

Fix $u$ row positions $U$ and a set of column positions $V$ with $m-|V|<\delta m$.
Suppose $\ell=\floor{\log(n/u)}\ge\ell_0$, $r=8\ell$ and $u>r+2$.
Allow tests on either side separately and $m_0$ forbidden pairs as in Lemma~\ref{lem:orientation}, where
$A=x_U$, $B=y_V$ and $C$ is the remaining input.
Suppose all inputs passing the tests have the same value of $f$ from Theorem~\ref{th:main}.
If their density is $2^{-\Delta}>0$, then
\begin{equation}\label{eq:damage}
 \copyeq{Delta + 2 sqrt((ln 2) m_0 Delta) >= u - r - 2}
 {\Delta+2\sqrt{(\ln2)m_0\Delta}\ge u-r-2}.
\end{equation}
Indeed take the uniform law on the passing inputs. Then $I(A;B\mid C)\le\Delta$ by the entropy chain rule.
For each fixed $C,O$ of positive probability the support of $(A,B)$ lies in a rectangle that still passes all tests.
One may take the product of the two projections of the support, since every forbidden pair has one side forced to zero.
For $a$ rows the rectangle has relative size at most
\[
 2^{-u}a\min(1,2^{2r+r^2}a^{-r})\le2^{-u+r+2}
\]
by the moment argument of Section~\ref{sec:rectangle}.
All nonzero frequencies meet $V$, so there is no exceptional choice of columns here.
This gives $\Ent(A,B\mid C,O)\le |V|+r+2$.
On the other hand $\Ent(A,B\mid C)\ge u+|V|-\Delta$.
Subtract and apply \eqref{eq:orientation}.

\subsection{Guessing gate values}

Let a fan-in-two circuit with $s$ gates compute either function in Theorem~\ref{th:main}.
Write $X$ for the full input in this subsection and $Z_W$ for the actual vector of values of gates in a set $W$.
Each predictor for a gate can use the bits in a common set $R$ and at most $l$ other input positions fixed for that gate. There is no bound on the computation of the predictors.
Fix $0<\rho<\min(1,\delta)$ and a sufficiently large constant $k_0$.
Set
\begin{equation}\label{eq:gatepar}
 \copyeq{k = max(k_0,4(l+1)(s+1)/n), b = floor(rho n / (32(l+1) k)), u = floor((n/8) (rho/(16k))^k)}{k=\max\{k_0,4(l+1)(s+1)/n\},\quad
 b=\floor{\frac{\rho n}{32(l+1)k}},\quad
 u=\floor{\frac n8\left(\frac{\rho}{16k}\right)^k}}.
\end{equation}

\begin{theorem}[Gate values]\label{th:gate}
Suppose $\copyeq{l <= k}{l\le k}$, $\copyeq{u^2 / (s+u) tends to infinity}{u^2/(s+u)\to\infty}$, and removing $W$ leaves components of at most $b$ gates each.
For uniform $X$, $\copyeq{|R| <= rho n / 16}{|R|\le\rho n/16}$ and any predictors $P_W$ as above,
\begin{equation}\label{eq:guess}
 \copyeq{E_(X_R) max_e Pr(Z_W xor P_W = e given X_R) <= 2^(-c u^2 / (|W| + u))}
 {\E_{X_R}\max_e\Pr[Z_W\oplus P_W=e\mid X_R]\le 2^{-c u^2/(|W|+u)}}
\end{equation}
for a constant $\copyeq{c > 0}{c>0}$. In particular $\copyeq{|W| = Omega(u)}{|W|=\Omega(u)}$.
\end{theorem}
\begin{proof}
Take any function $e(X_R)$ and prescribe $Z_W=P_W\oplus e(X_R)$.
Also prescribe one output bit. Each remaining component can now compute all its gate values in topological order.
The only extra tests are the consistency of the prescribed gate values and agreement with the prescribed output.
If these tests pass, induction on all the gates gives the actual computation.

Outside $R$, each component uses at most $2(l+1)b$ inputs. Indeed each incoming wire from an input needs one bit, and each from a deleted gate needs at most $l$ bits there.
Summing over receiving gates gives at most $2(l+1)s\le kn/2$ even if a predictor is used more than once.
To check a deleted gate we need its prescribed output and the two incoming bits.
An incoming bit from a remaining component is computed there. Each other bit needed for a test is a function of at most $l+1$ positions outside $R$.
Count these small functions with multiplicity. Their total support size is at most $3(l+1)s\le3kn/4$.
The output designation just checks the value of the output gate, which may be checked where that value is computed.
At least $n/2$ row positions outside $R$ occur in at most $4k$ of the small functions.
Over these eligible positions the average number of incident components is at most $k$.

Independently put each component on the left with probability $\pi=\rho/(16k)$.
For an eligible position incident to $d\le2k$ components, the probability that all of them are on the left is $\pi^d$.
Conditional on this event they use at most $\rho n/8$ column positions outside $R$, and the other left components use at most $\rho n/32$ in expectation.
By Markov's inequality, with conditional probability at least $1/2$ the total is at most $\rho n/2$.
By convexity of $\pi^d$, subtracting the contribution with $d>2k$, some partition meets this budget and leaves at least
$(n/4)(\pi^k-\pi^{2k})\ge u$ eligible positions incident only to left components.

Take $U$ to be $u$ such positions. Put each small function touching $U$ on the left and the others on the right.
The extra column cost on the left is at most $4k(l+1)u\le\rho n/4$ for large $k_0$.
Including $R$, the left sees at most $\rho n$ column bits. Let $V$ consist of all remaining column positions.
The right uses no position of $U$.
This placement charges inputs to incoming wires of components and to individual tests separately.
It requires no bound on the fan-out of a gate in $W$.

Each consistency test forbids at most four triples of bit values.
Each forbidden triple gives a forbidden pair by taking the conjunction of its requirements on each side.
Tests on a single side, including the output test, cost no pairs.
Thus \eqref{eq:damage} applies with $m_0\le4|W|$.
Here $\ell\ge\ell_0$ by choice of $k_0$ and $r=o(u)$.
Indeed $r=O(1+k\log k)$ and $u$ is linear in $n$ for bounded $k$.
For $k>k_0$ the inequality $l\le k$ implies $s+1\ge n/8$, whence $u/\sqrt n\to\infty$ along such lengths and $r=O(\log n)$.
For either prescribed output let $2^{-\Delta}$ be the passing density, omitting empty events. In \eqref{eq:damage}, $u-r-2\ge 3u/4$ for large $u$.
If $\Delta<u/4$, then $2\sqrt{4(\ln 2)|W|\Delta}\ge u/2$.
Together with the alternative $\Delta\ge u/4$ this yields $\Delta\ge c' u^2/(|W|+u)$.
Sum over the two output values and absorb the factor two using the divergence hypothesis.
Choosing $e(X_R)$ to maximize the conditional mass proves \eqref{eq:guess}.
Its left side is at least $2^{-|W|}$.
\end{proof}

\begin{corollary}\label{cor:core}
Fix a constant $C$ and a nonnegative integer $l$. For $s\le Cn$ and any $R$ as above, there are constants $\eta,c_2,c_3>0$ with the following property.
For any input law with $\Ent(X)\ge N-\eta n$, there is an induced gate subgraph $H$ with at least $c_2 n$ vertices of bounded fan-out in the original circuit.
If $H=A\sqcup B\sqcup D$ with no wire between $A,D$, then $|B|\ge c_3\min(|A|,|D|)$.
On the same graph, for every $U\subseteq H$ and every allowed prediction,
\begin{equation}\label{eq:core}
 \copyeq{H(Z_U xor P_U given X_R) >= c_3 |U|}
 {\Ent(Z_U\oplus P_U\mid X_R)\ge c_3|U|}.
\end{equation}
\end{corollary}
\begin{proof}
Take $k_0\ge l$. Then $b\ge c_2n$ and the bound in \eqref{eq:guess} is at most $2^{-2\eta n}$ for suitable constants.
For any separator $W$ as in that theorem put $Y=Z_W\oplus P_W$.
Let $\nu$ be the given law and $q$ its conditional law of $Y$ given $X_R$.
Extend the conditional laws arbitrarily to null events.
By \eqref{eq:guess} the sum of $q(Y(x)\mid x_R)$ over all inputs is at most $2^{N-2\eta n}$.
Applying Jensen's inequality to the logarithm of $q(Y\mid X_R)/\nu(X)$ gives
$\Ent(X)-\Ent(Y\mid X_R)\le N-2\eta n$.
Thus the minimum cost $a(W)=\min_{P_W}\Ent(Y\mid X_R)$ is at least $\eta n$.
Defined on all gate sets, this cost is monotone, subadditive and at most the cardinality, by restriction and combination of predictors.

Remove gates of fan-out greater than $8C/\eta$, at cost at most $\eta n/4$ by counting wires.
In any remaining part of size greater than $b$, remove a subset $U$ of cost below $c_3|U|$ if possible.
Otherwise, if the asserted separation inequality fails, remove $B$ and split into $A,D$.
A part admitting neither operation gives $H$.
The first kind of removal costs at most $c_3 Cn$ altogether.
Charge each split to its smaller side at rate $c_3$ per gate.
A charged gate enters a part of at most half its former size, so is charged at most $1+\max(0,\ceil{\log(C/c_2)})$ times.
For sufficiently small $c_3$ the total cost is less than $\eta n$.
It is therefore impossible to end with all parts of size at most $b$.
\end{proof}

\section{Scope of the bounds}\label{sec:limits}

The two main losses have different sources.
For ordinary randomized probes one must make a short set of intervals contain all visits to enough addresses.
At multiplicity $k$ the simple selection estimate costs a factor roughly $(C_0 k L)^k$.
For nondeterministic probes one must keep conditional dependence small while disclosing canonical terms.
The argument uses a logarithmic range of channel parameters of order $(K\ln K)^2$.
The equality example after Lemma~\ref{lem:drop} concerns a single disclosure. It does not show that this range is necessary.

Three questions remain. Can the logarithmic factor in Corollary~\ref{cor:count} be attained without a predictability hypothesis?
Can the unrestricted nondeterministic bound reach the randomized order without a local multiplicity assumption?
Finally, can a single family combine the logarithmic-space coefficient algorithm in Section~\ref{sec:explicit} with the linear gate count of Section~\ref{sec:linear}?
\clearpage
\appendix
\section{Finite examples and identities}\label{sec:calc}

The following calculations illustrate identities used in the proofs.
They require Python 3.10 or later and the standard library.
Run \texttt{python run.py} in the extracted directory, or run any of the five modules separately, with assertions enabled.
All inputs are generated by the modules. None of the asymptotic bounds relies on a finite experiment.

\begin{description}[leftmargin=1.5em,style=nextline]
\item[\texttt{rows.py}]
Enumerate binary Gram sums, check the four-point count for all $255$ nonempty subsets of the three-bit cube, and compare Gram sums with row products of a small quadratic map.
Check field reduction and the Frobenius tests in \eqref{eq:moore}. Compare the outer code at $n=601$ with the sum of its binary columns and evaluate the moment in \eqref{eq:high} by direct averaging.
\item[\texttt{certificates.py}]
Use finite ordered lists on biased inputs.
Compute the bias, the variance loss, the entropy deficit after thinning, and both sides of \eqref{eq:deriv} independently.
Check the equality example for \eqref{eq:drop}. For four ordered lists on three correlated bits, average over the mark at a selected position separately and verify the H\"older step in \eqref{eq:weighted} for all three nontrivial sample sizes.
\item[\texttt{intervals.py}]
Enumerate adaptive paths with repeated addresses.
Check the subset weights and the second moment in \eqref{eq:pairCS}--\eqref{eq:overlap}, verify the product classes in Theorem~\ref{th:predict}, and distinguish the two masses in Example~\ref{ex:slices}.
With one parity bit of advice, compare the set of incorrectly predicted memberships with the set of incorrect counts on each erased block.
\item[\texttt{differences.py}]
Enumerate small Hankel blocks and the prescribed Schur complements.
Compute quadratic Fourier coefficients and alternating-form ranks, and count radical tuples as in Theorem~\ref{th:polar}. Recover the two ranks in Proposition~\ref{prop:threshold} by taking first differences of monomial truth tables on six bits for $j=2,3,4$.
\item[\texttt{separators.py}]
For two forbidden pairs compute the information cost of the random orientations in \eqref{eq:orientation}.
Use rational upper and lower bounds for logarithms and check the balanced choice for disjoint sets.
\end{description}

On three free bits, $176$ ordered quadruples have zero Gram sum.
Among the $127$ nonzero messages $a+bX+cX^2$ with $0\le a,b<8$ and $0\le c<2$ in the binary basis, the numbers with zero, one or two vanishing evaluation pairs are $85,28,14$.
The four sign moments in the two-bit example are all $7/256$.
The ordered lists give seven equality examples for \eqref{eq:drop}. The weighted visit calculation uses $3\,642$ conditional laws before the final mark.
In the path example the signed mean is $-3/64$ and the projected second moment is $481/1152$.
The rectangle calculation checks $23\,452$ classes. Among $65\,536$ one-sided prediction trials, $51\,248$ have no error on the erased block and $58\,960$ have at most one. In Example~\ref{ex:slices}, exactly $64$ of the $256$ inputs are accurate.
Among the alternating forms in dimension five, the counts at ranks $0,2,4$ are $1$, $155$ and $868$, respectively.
The two coefficient-rank formulas apply in $1\,995$ cases with direction in $E_H$ and $10\,101$ with direction outside.
Of $511$ nonempty supports for the two forbidden pairs, $37$ are products.
The channel and bias examples use high-precision logarithms. The counts and rational identities are exact.

\end{document}